\documentclass[11pt]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=5.84in,textheight=8.64in,centering,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{
  pdftitle={Quantitative Euler hydrodynamics through shocks for fixed-rate particle systems},
  pdfauthor={Mark Gladden - Astra 6.3}
}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Ber}{\operatorname{Ber}}
\newcommand{\Ent}{\operatorname{Ent}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\one}{\mathbf 1}
\newcommand{\cE}{\mathcal E}
\newcommand{\cL}{\mathcal L}
\newcommand{\cR}{\mathcal R}
\newcommand{\cU}{\mathcal U}
\newcommand{\cJ}{\mathcal J}
\newcommand{\av}[1]{\left\langle #1\right\rangle}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\arxiv}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}}
\DeclareMathOperator{\sgn}{sgn}
\allowdisplaybreaks[2]
\title{Quantitative Euler hydrodynamics through shocks for fixed-rate particle systems}
\author{Mark Gladden - Astra 6.3\\[3pt]\normalsize EQP.ai research laboratory}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We prove a quantitative Euler estimate through shocks for fixed finite lists of conservative binary word substitutions with cyclic balance, uniform control of adjacent exchange energy and concave or convex signed displacement current. On a ring of $N$ sites the height at microscopic time $Nt$ follows the viscosity evolution of its actual initial lift to accuracy $O(\gamma)$ on bounded intervals of $t$. The failure probability is at most $C N^C \exp(-cN\gamma^8)$ for small $\gamma$ with $N\gamma^{37}$ sufficiently large, uniformly over deterministic initial words. The proof tests spatially localized conditional entropy against the evolving height under changes of path law. For nonaffine current we obtain a power bound on specific relative entropy at each positive Euler time, even after conditioning on events of probability at least $\exp(-\sqrt N)$. Local equilibrium holds in spatial average. We also treat finite capacities with modified powers and small perturbations on a longer time scale. At unit rates for $10\to01$ and $1110\to0111$ the current is nonconcave. The comparison holds when the reference densities all lie in one of two separate intervals. A proposed front from $1/10$ to $1/4$ passes the thermodynamic entropy test. On any fixed spacetime box containing an interior point of this front, agreement of heights up to a constant within a sufficiently small fixed tolerance has exponentially small probability from every initial word. The actual evolution remains undetermined.
\end{abstract}

\section{The fixed-rate comparison}\label{sec:main}

Take a continuous-time particle system on a ring of $N$ sites. Its rules are
translates of a fixed finite list of substitutions $u_\alpha\to v_\alpha$
of binary words, each conserving the number of ones. A Poisson clock of
rate $c_\alpha>0$ at each translate proposes the substitution, executed
when the source word is present. All clocks are independent. Include the
entire context of each rate in its word. By listing the possibilities for
unused letters, take a common width $K$ with offsets $0,\ldots,K-1$.
Drop self moves and retain the labels of coincident moves. No rate
depends on $N$. We take rings longer than the rule windows. In the
balance test below, shorter cyclic words are read periodically.

Write $b_{\alpha l}=v_{\alpha l}-u_{\alpha l}$,
$s_{\alpha a}=\sum_{l=0}^a b_{\alpha l}$ and let $\nu_r$ denote independent
Bernoulli bits of mean $r$. The signed displacement and current are
\begin{equation}\label{eq:current}
 \Delta_\alpha=\sum_{l=0}^{K-1}l b_{\alpha l}
        =-\sum_{a=0}^{K-2}s_{\alpha a},\qquad
 J(r)=\sum_\alpha c_\alpha\nu_r(u_\alpha)\Delta_\alpha .
\end{equation}
The second expression for $\Delta_\alpha$ uses $s_{\alpha,K-1}=0$.
A jump starting at $j$ transports $-s_{\alpha a}$ units across the cut
after $j+a$. Indeed the mass change to the left of this cut within
the word is $s_{\alpha a}$. The difference of incoming and outgoing
currents at each site is therefore $b_{\alpha a}$, including the
two ends if $s_{\alpha,-1}=s_{\alpha,K-1}=0$. A jump across three
bonds counts at all three. At a fixed cut there is one translate
for each offset $a$, so the mean flux under $\nu_r$ is precisely
$J(r)$, even for a rule that moves several particles in both directions.

We impose two assumptions on the list of rules.
\begin{itemize}
\item \emph{Cyclic balance.} Put
$d=\sum_\alpha c_\alpha(\one_{v_\alpha}-\one_{u_\alpha})$,
where a word indicator tests the entire window. The sum of its translates
on every cyclic word is zero.
\item \emph{Adjacent energy.} On a finite line keep precisely the translates
whose full windows fit. For a probability mass function $u$ on line configurations put
\[
 \cE_L(\sqrt u)=
 \sum_{j,\alpha}\ \sum_{\eta:\,\eta_{j:j+K-1}=u_\alpha}
 c_\alpha\big(\sqrt{u(T_{j\alpha}\eta)}-\sqrt{u(\eta)}\big)^2 ,
\]
where $T_{j\alpha}$ makes the indicated substitution. Write
$\cE_{\rm adj}$ for the same expression with just $10\to01$ at rate one.
For a constant $C$ independent of length and law require
\begin{equation}\label{eq:energy}
 \cE_{\rm adj}(\sqrt u)\le C\big(\cE_L(\sqrt u)+1\big).
\end{equation}
A fixed number of end bonds can be omitted on the left. Their total
cost is bounded. A uniformly positive component of the right exchange
in every context suffices.
\end{itemize}

Write $X(u)$ for the row at microscopic time $u$ and $\eta_i(t)=X_i(Nt)$.
On the cover of the ring define $H(0,0)=0$ and give the interpolated
height $H$ increments
\[
 H(t,i/N)-H(t,(i-1)/N)=-\eta_i(t)/N.
\]
At each jump add $-s_{\alpha a}/N$ at the affected cuts, repeated
periodically, and interpolate linearly in space. This prescribes the
time-dependent additive constant by current, even at the seam.
The height drops by the mean occupation per period. Paths are taken
right continuous in time.

For concave $J$ and initial lift $U_0=H(0,\cdot)$ define
\[
 L(z)=\max_{0\le r\le1}(J(r)-rz),\qquad
 U(t,x)=\inf_{z\in\R}\{U_0(x-tz)+tL(z)\}.
\]
We will verify the equation $U_t=J(-U_x)$ in the viscosity sense and
the entropy selection for the density $-U_x$.
For convex $J$ use the reflected formula, applying the concave one
to $-J$ with initial lift $-U_0(-x)$ and reflecting back.

\begin{theorem}[Euler height estimate]\label{th:main}
Under cyclic balance and \eqref{eq:energy}, suppose the current
\eqref{eq:current} is concave or convex on $[0,1]$. For each $T<\infty$
there are positive constants $C_T,c_T,C_0,\gamma_0$ such that
\begin{equation}\label{eq:main}
 \sup_{\eta}\PP_\eta\left\{
   \sup_{\substack{0\le t\le T\\0\le x\le1}}
   |H(t,x)-U(t,x)|>C_T\gamma\right\}
 \le C_T N^{C_T}\exp(-c_T N\gamma^8)
\end{equation}
whenever $0<\gamma\le\gamma_0$ and $N\gamma^{37}\ge C_0$.
The comparison uses the initial lift of each deterministic input $\eta$.
No lower bound on the magnitude of the curvature is needed.
\end{theorem}

For example, $\gamma=N^{-1/40}$ gives an exponent of order $N^{4/5}$.
A fixed tolerance gives exponential decay in $N$. The same bounds hold
conditionally on random inputs independent of future clocks. A common
event of good clocks for all inputs is a different question. The supremum
in \eqref{eq:main} is outside the probability.

\subsection{An example with a missing jump length}

Consider
\[
 10\longrightarrow01\quad\text{at rate }1,\qquad
 1110\longrightarrow0111\quad\text{at rate }\lambda .
\]
This is the example of Quastel and Valk\'o \cite[example (3), p.~6]{QV}.
For a distance $d=1,3$ the column per unit rate is the product on
the last $d$ positions minus the product on the first $d$ positions
of the window of length $d+1$. Summing over any padding gives the
same difference.
Thus balance holds, the first clock gives \eqref{eq:energy}, and
\[
 J_\lambda(r)=(1-r)(r+3\lambda r^3),\qquad
 J_\lambda''(r)=-2+18\lambda r-36\lambda r^2 .
\]
The theorem covers $0\le\lambda\le8/9$, including zero curvature at
$r=1/4$ when $\lambda=8/9$.

For every $\lambda>0$ the configurations $1100\le1110$ with vacant
exterior give a test of order preservation. Occupation at the first
site starts equal and has respective time derivatives $0,-\lambda$.
An order-preserving semigroup would order those derivatives in the
other direction. For negative-prefix heights put an extra particle far
to the right in the first configuration to equalize totals. The second
height is weakly lower with equality just after site one, where its
current is $\lambda$ against zero. This also contradicts preservation
of that height order. Neither test relies on choosing a particular
coupling.

Energy control matters independently of balance. Allow only swaps
of a particle with a hole two sites to its right, regardless of the
middle bit. The column telescopes and $J=2r(1-r)$. An alternating row
on an even ring is frozen. Its initial lift is within $1/N$ of the
line of slope $-1/2$, whose predicted rise is $t/2$. The point mass
on this row has zero rule energy and adjacent energy of order $N$.

\subsection{Method and relation to earlier work}

Attractive systems admit powerful Euler theorems, including the strong
law of Bahadoran, Guiol, Ravishankar and Saada
\cite[Theorem 2.1]{BGRS}. Superposing clocks for the first vacancy
within a cutoff gives nonincreasing rates in the distance
\cite[pp.~12--14, \S6]{construct}. A cutoff of three includes distance
two. Deleting that distance in the example changes the order question.
Quastel and Valk\'o \cite[\S\S1--2, Theorem 1]{QV} develop the
divergence and coercivity framework for speed changes and study
equilibrium diffusivity. Here the input can be any fixed word.

Fritz and Nagy \cite[p.~368, Theorem 1.1, \S3.2]{FN} discuss
nonmonotone nearest-vacancy rates and the use of one entropy. They
localize entropy by nested spatial conditioning. Their relaxation
theorem uses, among its scale conditions,
$\varepsilon\sigma^2\to\infty$ and $\varepsilon\sigma\to0$ for
stirring strength $\sigma$. Our rates stay fixed relative to one
another. The deterministic strategy owes much to the one-entropy
criteria of Panov \cite[Theorem 1]{Panov} and De Lellis, Otto and
Westdickenberg \cite[Theorem 2.3 and Corollary 2.5]{DLOW}, and to
the quantitative Burgers comparison of Lamy and Otto
\cite[Proposition 7 and Lemma 8]{LO}. Their scalar hypotheses cannot
be presumed for the random block densities below. In particular
averaging $J$ need not commute with taking a mean, and small errors
on smooth tests give no bound on the positive variation of a signed
entropy production measure. The estimate here is an upper tail.
For the path large deviation problem in totally asymmetric simple
exclusion see Quastel and Tsai \cite[\S2.6]{QT}.

Sections~\ref{sec:cost} and \ref{sec:micro} derive a weighted entropy
inequality under path conditioning. The weight observes the height
slightly to the left of the bit whose conditional log probability it
multiplies. Section~\ref{sec:contact} compares at a contact with a
deterministic solution while retaining every possible block density.
Section~\ref{sec:exact} uses integrated current to recover specific
entropy at an exact time, following Kosygina's approach for simple
exclusion \cite[Theorems 3.1, 3.2 and 4.1]{Kos}.
Sections~\ref{sec:ranges} and \ref{sec:long} treat restricted data
and a longer time scale. Sections~\ref{sec:cut} and \ref{sec:restart}
return to the example at $\lambda=1$. A comparison with an attractive
process gives a product-input bound at a moving cut. A separate
argument transfers it to a spacetime exclusion for arbitrary inputs.
Section~\ref{sec:capacity} gives the finite-capacity extension.
The model-specific estimates and the deterministic comparison used in
the proofs are derived below.

\section{Balance, path entropy and local replacement}\label{sec:cost}

All logarithms are natural. We use $D(P\Vert Q)=\int\log(\mathrm dP/\mathrm dQ)\dd P$
for relative entropy when $P\ll Q$, taking $+\infty$ otherwise, and
$\|\cdot\|_{\TV}$ for half the $\ell^1$ distance between probabilities.
Constants in local estimates may depend on the list, fixed spatial
and temporal bounds and a fixed finite collection of offsets. They
are uniform in the initial distribution.

\subsection{Column potential and localization of the energy}

View each word of width $K$ as a directed edge from its prefix to its
suffix of length $K-1$. Every directed cycle reads a periodic sequence.
Cyclic balance makes the sum of $d$ along it zero. The graph is strongly
connected, since one can append the letters of any destination. Integrate
$d$ from a root to define $g$ on the vertices. Closing two paths by a
common return path proves independence of path. Thus, with subscripts
denoting starting sites,
\[
 d_j=g_{j+1}-g_j,\qquad G(r)=\E_{\nu_r}g .
\]
In particular the total column defect of the line is bounded by
$2\|g\|_\infty$. On rings balance is exactly stationarity of counting
measure, since each substitution is a bijection between its source and
target cylinders. Conservation then gives stationarity on each count
slice and of every homogeneous product. Overlap potentials also occur
in the invariance criteria of Fredes and Marckert
\cite[Theorems 1.19 and 2.2]{FM}.

Pair $d$ with $\sum_{l=0}^{K-1}l\eta_l$ under $\nu_r$. The equal
probabilities of source and target give \eqref{eq:current}. In
the suffix term reindex the bits of $g$ starting at zero. Each
gains weight one, while the last bit in the prefix term is
independent of $g_0$. Thus
\[
 J(r)=\E_{\nu_r}\!\left[g_0\sum_{l=0}^{K-2}(\eta_l-r)\right]
     =r(1-r)G'(r),
\]
where the second equality follows by differentiating the product
probabilities for $0<r<1$. Hence the thermodynamic entropy and flux satisfy
\begin{equation}\label{eq:thermo}
 \begin{aligned}
 J(r)&=r(1-r)G'(r), & e(r)&=r\log r+(1-r)\log(1-r),\\
 q(r)&=e'(r)J(r)-G(r), & q'(r)&=e'(r)J'(r).
 \end{aligned}
\end{equation}
Take continuous extensions of $e,q,e'J$ at the pure states, using
$J(0)=J(1)=0$.

\begin{lemma}\label{le:half}
Both assumptions of Theorem~\ref{th:main} on balance and energy
follow if, on an unbounded sequence of even rings, the uniform
half-filled slice is stationary and \eqref{eq:energy} holds with
ring energies and a common constant for laws on that slice.
Conversely, \eqref{eq:energy} on lines implies its analogue for all
laws on all sufficiently large rings.
\end{lemma}
\begin{proof}
For any cyclic test word repeat it a growing number of times occupying
at most half of an available ring, then fill with a constant run of
ones and one of zeros to reach half filling. Stationarity says the
column sum is zero at this configuration. Constant windows have
$d=0$ and the junctions cost $O(K)$ terms. Division by the number
of repetitions proves cyclic balance.

For a line law of length $m$ and fixed count $k$, take an available
ring of length $n>2m+2K$. Extend independently on the complement
by the uniform law of count $n/2-k$. Use the square root of the
resulting mass function in the ring comparison. The common
normalization cancels if densities relative to the uniform slice
are used. Internal energies recombine exactly, external moves have
zero energy, and each of the boundedly many labels crossing the two
seams costs at most $2c_\alpha$ by the cylinder bijection and
$(\sqrt x-\sqrt y)^2\le x+y$. Keep just internal adjacent terms
on the left. For mixed counts average these bounds with the count
probabilities. Indeed each energy edge stays in one slice, where
the squared root difference scales by the probability of the slice.
In the converse direction cut a ring open. This discards at most a
bounded adjacent cost and keeps a subset of the rule energy.
\end{proof}

\subsection{Two flow costs for the same change of path law}

On a line of length comparable to $M$ or a ring of that size use
time $s$ with generator $M$ times the microscopic generator, on a
bounded interval. Real $M$ is allowed. Let $W$ be a law on labelled
paths of finite relative entropy against the original law. Its marginal
at $s$ is $u_s$. Write $K_{\rm dyn}$ for the entropy against the
original transitions started with the initial marginal of $W$.
The chain rule subtracts the initial divergence from the total to
give this quantity. Conditioning on an event of probability $p$
costs $\log(1/p)$ in total. Projection from a larger experiment can
only lower it. Unobserved labels may be restored by their original
conditional kernel.

Index an edge by its full source state $\eta$, translate and label,
and abbreviate the target by $T\eta$. Write $M f(s,\eta)\dd s$
for its expected jump count under $W$, suppressing label indices.
These measures are finite by Poisson exponential moments and the
entropy inequality, and absolutely continuous since a time-null set
receives no original marks. Set
\[
 \begin{aligned}
 a^+&=c_\alpha u_s(\eta), & a^-&=c_\alpha u_s(T\eta),\\
 \Phi(f,a)&=f\log(f/a)-f+a, & K_\pm&=\int\sum\Phi(f,a^\pm)\dd s .
 \end{aligned}
\]
Here $\Phi(0,a)=a$ and $\Phi(f,0)=+\infty$ for $f>0$. Sums count
all labelled edges. Let $S(u)=\sum u\log u$. On any subinterval,
with brackets denoting final value minus initial value,
\begin{equation}\label{eq:budget}
 K_+\le K_{\rm dyn}/M,\qquad
 [S(u)]/M=K_+-K_-+\int\E_{u_s}\sum_j d_j\dd s .
\end{equation}
The first inequality uses the entire dynamic budget if necessary.

Indeed for a bounded deterministic field $z$ on time and edges the
exponential of the sum of $z$ at jumps minus the integrated original
rates times $e^z-1$ has mean one conditionally on the start. This is
the likelihood ratio obtained by multiplying the rates by $e^z$,
as follows by multiplying jump densities and holding probabilities.
The entropy inequality, obtained by Jensen applied after a change
of measure, gives
\[
 M\int\sum\{fz-a^+(e^z-1)\}\dd s\le K_{\rm dyn}.
\]
Use zero off the subinterval and maximize by truncated log ratios.
The integrands increase to the optimal values. This argument does
not assume that $W$ is Markov. The marginal counting equation is
$\partial_s u_s=M\sum(f_{\rm in}-f_{\rm out})$ at each state.
It gives absolute continuity and, at positive masses,
\[
 \frac1M\frac{\mathrm d}{\mathrm ds}S(u_s)
 =\sum f\log(a^-/a^+)
 =\sum\{\Phi(f,a^+)-\Phi(f,a^-)+a^--a^+\}.
\]
The linear sum is the expected column sum.

At zero masses first mix the pair $(u,f)$ with a fraction $\delta>0$
of the marginal and flow of a true evolution started from fair
independent bits. At fixed size its masses are bounded below on
the slab by no-jump probabilities times the initial masses.
The counting equation is linear. Joint convexity bounds the mixed
forward cost, and the identity bounds the reverse cost by the
entropy range and bounded column term. Lower semicontinuity gives
finiteness of the limiting reverse cost. For either sign the
mixed cost has limsup at most the unmixed cost by convexity, since
the auxiliary flow has finite costs at this fixed size. Fatou's
lemma gives the opposite inequality for the liminf. This proves
\eqref{eq:budget}, including the linear contributions at zero flow.
The same regularization will be used for conditional logarithms.

Throughout the local argument suppose $K_{\rm dyn}\le M\lambda_0$
with $0\le\lambda_0\le1$. Then $K_+\le\lambda_0$, $K_-\le C$.
Since $(\sqrt f-\sqrt a)^2\le\Phi(f,a)$ by elementary convexity,
splitting the difference through $\sqrt f$ gives
\[
 \int\cE_L(\sqrt{u_s})\dd s\le2(K_++K_-),\qquad
 \int\cE_{\rm adj}(\sqrt{u_s})\dd s\le C.
\]
On a ring the column sum vanishes, so $[S]/M\le K_+$ on each
subinterval. Later, in microscopic time, the same identities have
time multiplier one and no division of entropy by volume.

\subsection{Conditional block entropy}

Partition into consecutive blocks of comparable lengths
$B\asymp M^{1/3}$. Write $r_i$ for the empirical fraction in the
block containing $i$. In local formulas we shorten it to $r$.
Spatial sums carry factor $1/M$ and time integrals have no
normalization by duration. We first prove the static estimate behind
the replacements. Compare the multislice bound of Salez
\cite[Theorem 5]{Salez}.

\begin{lemma}\label{le:slice}
On the uniform binary slice $\pi$ of length $b$ and any count, for
$v\ge0$ one has
\[
 \Ent_\pi(v^2)\le C b^2\log(2b)
 \sum_{i=1}^{b-1}\E_\pi (v(\eta^{i,i+1})-v(\eta))^2 ,
\]
where $\Ent_\pi(Y)=\E_\pi(Y\log Y)-\E_\pi Y\log\E_\pi Y$
and the superscript transposes two letters.
\end{lemma}
\begin{proof}
Start with $b$ distinct labels uniformly permuted. Let $A_b$ be
the entropy constant for the sum over all unordered transpositions,
with $A_1=0$. Reveal the label at a fixed position and average the
entropy chain rule over that position. The conditional term contributes
at most $(1-2/b)A_{b-1}$ per pair. For the other term let $z_i$ be
the conditional root second moment given revealed symbol $i$.
Normalize $\E v^2=1$. On $[0,\sqrt b]$,
\[
 z^2\log z^2-z^2+1\le C\log(2b)(z-1)^2
\]
by Taylor expansion near one and direct bounds elsewhere.
Also $\E(z-1)^2\le2\Var z$. Couple the completions for symbols
$i,k$ by interchanging those labels. The squared difference of
the two norms is at most the conditional mean squared difference
of $v$. For uniform $k$ the partner position is uniform given the
permutation. Averaging also the revealed position therefore gives
\[
 A_b\le(1-2/b)A_{b-1}+C\log(2b)/b^2 .
\]
Multiplying by $b(b-1)$ and summing yields
$A_b\le C\log(2b)/b$. Identifying a prescribed subset of labels
as ones proves this bound on every binary slice.
Route a transposition by adjacent transpositions from one end
to the other and back, of length at most $2b$. Each bond is used
at most twice per pair and by at most $b^2$ pairs. All intermediate
permutations preserve the uniform law. Cauchy--Schwarz gives the
additional factor $O(b^3)$, as required.
\end{proof}

For each block $D$ let $a_D(s)$ be the expected divergence of its
conditional law given the exterior and its own count from the
uniform slice at that count. Apply Lemma~\ref{le:slice} to the
root density on each fibre. Multiplication by fibre probabilities
recombines internal adjacent energies, since those transpositions
preserve the conditioning. Both orientations cost only a factor two.
The cost of passing from that slice to independent bits at $r$
is at most $\log(|D|+1)$, since the count is a binomial mode.
Consequently
\begin{equation}\label{eq:block}
 D_0:=\frac1M\int\sum_D(a_D(s)+\log(|D|+1))\dd s
 \le C\left(\frac{B^2\log(2B)}M+\frac{\log(2B)}B\right).
\end{equation}
Conditioning instead on previous blocks and this count lowers the
averaged divergence by convexity. All the references here are
probability measures for a \emph{fixed} revealed count.

\subsection{Windows, realized logs and changes of measure}\label{sec:replace}

Here are the three forms of replacement we use. On the line the
spatial past is read from its left end. For marginal arguments on
the ring choose an arbitrary seam.

\paragraph{Finite windows.}
Condition on previous blocks and the current count. The sum of
marginal divergences on disjoint windows within the block is at
most its conditional divergence from product, by the chain rule.
Color the translates of a fixed finite window in a bounded number
of disjoint classes. Pinsker's inequality and Cauchy--Schwarz
therefore allow replacement of a bounded window function by its
product expectation at $r$ with error $C\sqrt{D_0}$ times its bound
in the integrated spatial average. More precisely one averages the
absolute differences of \emph{conditional expectations}. The
corresponding absolute deviations of the window values themselves
can be large. The function may also depend on the revealed count and
previous blocks. All needed offsets are included jointly.

In applications $h_i=C_*-\sum_{l\le i}\eta_l/M$ on the line, with
$C_*$ fixed. Freeze smooth coefficients of position and height at
the preceding block edge. They are then known from previous blocks.
Freezing and restoring each cost at most $C B/M$ times the Lipschitz
bound, since the heights are spatially Lipschitz in scaled coordinates.
A fixed number of sites per block and any incomplete block can be
discarded for bounded functions at cost $O(B^{-1}+B/M)$ times their
bound.

\paragraph{Realized logs.}
Let $P_i$ be the conditional law of $\eta_i$ given its strict past
under $u_s$, and $P_i^*$ that law given also the current block count.
The integrated sums divided by $M$ of the expected divergences
\[
 D(P_i^*\Vert\Ber(r)),\qquad D(P_i^*\Vert P_i)
\]
are bounded respectively by $D_0$ and $C\log(2B)/B$. For the first
apply the product chain rule after revealing the count. For the
second, summing over the block gives the mutual information of the
block with its count given previous blocks, at most the entropy of
that count. Equivalently the sum of expected log ratios telescopes
to the difference of the two block conditional entropies.

For probabilities $P,Q$,
$\E_P|\log(P/Q)|\le D(P\Vert Q)+2\|P-Q\|_{\TV}$,
since $\log x\le x-1$ bounds the negative part. Insert the realized
log of $P_i^*$ between
$\ell_i=\log P_i(\eta_i)$ and $\log\Ber(r)(\eta_i)$.
The two conditional estimates give integrated average absolute error
$O(D_0+\sqrt{D_0})$. This step permits multiplication by a bounded
local factor. Next use finite-window replacement on the resulting
product log, of magnitude at most $\log |D|$ on possible letters.
Assign zero to impossible letters on pure blocks. A realized pure
letter has log zero.

\paragraph{Logs sampled by jumps.}
The change from $f$ to $a^+$ or $a^-$ in a normalized sum needs
control even on a block seam. For $Z=-\ell_i$ and $z\ge0$ one has
$u_s(Z>z)\le2e^{-z}$ by conditioning on the past. For a post-jump
log use this estimate on the target under $a^-$, changing variables
by the cylinder bijection. For a pre-jump log use $a^+$. For either
matching $a$ set $y=(Z-10\log M)_+$. The exponential duality used
in \eqref{eq:budget} gives
\[
 fy\le2\Phi(f,a)+2a(e^{y/2}-1).
\]
For logs at fixed offsets from each jump the multiplicities are
bounded. After time integration and division by $M$, the first term
costs $O(1/M)$. For the second, after the appropriate change of
coordinates, we can drop the cylinder restriction. Then
\[
 \E_{u_s}(e^{y/2}-1)
 =\tfrac12\int_0^\infty e^{v/2}
      u_s\{Z>10\log M+v\}\dd v\le 2M^{-10}.
\]
The normalized sum has this same order.
Also
\[
 \int\sum|f-a|\dd s
 \le\left(\int\sum(\sqrt f-\sqrt a)^2\dd s\right)^{1/2}
     \left(2\int\sum(f+a)\dd s\right)^{1/2}\le C\sqrt M .
\]
Indeed $\int\sum a\dd s=O(M)$ and
$f\le2a+2(\sqrt f-\sqrt a)^2$. The clipped change thus costs
$O(M^{-1/2}\log M)$ per normalized sum, and the same tail estimate
removes the clipping on the matching side. Only now need one drop
seams or freeze a coefficient. This procedure also bounds the
normalized absolute log sums against $f$ by a constant.

In particular all the preceding errors for fixed windows, including
the logarithmic factor in product replacement and first-order Taylor
errors below, are covered by a constant times
\[
 \cR_M=M^{-1/6}\log^2(2M).
\]
We retain this expression when comparing powers.

\section{An entropy inequality with a height argument}\label{sec:micro}

On the line use $h_i=C_*-\sum_{l\le i}\eta_l/M$ with a deterministic
constant even when the total is random. Take $A>4K+4$ fixed and
$w_i=w(s,i/M,h_{i-A})$ for a deterministic $C^{1,1}$ function
supported in space away from the ends, setting $w_i=0$ if the shifted site is absent. We require a fixed macroscopic
margin and bound the function, its first derivatives and their
Lipschitz constants on the bounded chart of possible arguments.
Translations of the spatial origin are harmless. Write
\[
 \begin{aligned}
 \cU_w^Y&=M^{-1}\sum_i\E_{u_s}(w_iY_i), &
 \av{F}&=M^{-1}\sum_i\E_{u_s}F_i,\\
 D_s w&=w_s+J(r)w_h, & D_x w&=w_x-rw_h .
 \end{aligned}
\]
Inside brackets derivatives are evaluated at the same arguments as
$w_i$ and $r=r_i$. The spatial shift places the height in the strict
past of the tested letter.

\begin{proposition}\label{pr:micro}
Under the local hypotheses of Section~\ref{sec:cost}, on any
subinterval and with $K_{\rm dyn}\le M\lambda_0\le M$,
\begin{equation}\label{eq:micro}
 \begin{aligned}
 \big[\cU_w^\ell\big]&\le
  \int\av{e(r) D_s w+q(r) D_xw}\dd s
      +\lambda_0\|w\|_\infty+O_w(\cR_M),\quad w\ge0,\\
 \big[\cU_w^\eta\big]&=\int\av{r D_s w+J(r)D_x w}\dd s+O_w(\cR_M),\\
 \big[\cU_w^1\big]&=\int\av{D_s w}\dd s+O_w(\cR_M),\qquad
 \int\av{D_x w}\dd s=O_w(\cR_M).
 \end{aligned}
\end{equation}
Here $|O_w(\cR_M)|\le C\|w\|_{C^{1,1}}\cR_M$.
Only the first inequality needs a sign. Its endpoint predictors
are those of the actual marginal under $W$.
\end{proposition}

\begin{proof}
Use the full-support regularization of \eqref{eq:budget} first.
Put $Q_i=\log u_s(\eta_{\le i})$, using the prefix marginal,
so $\ell_i=Q_i-Q_{i-1}$. In differentiating $\cU_w^\ell$, the
explicit derivative of $\ell_i$ has zero weighted expectation.
Given the strict past, $\sum_y P_i(y)\partial_s\log P_i(y)=0$
and $w_i$ is already known. The explicit time derivative of the
weight gives $\av{e(r)w_s}$ after the replacements. In the flow
term the time multiplier $M$ cancels the spatial $1/M$. Denote
a post-jump minus pre-jump difference by $\delta$. The increment is
\[
 w_i\,\delta\ell_i+(\delta w_i)\ell_i(T\eta).
\]
The old weight is used on the log difference, the new log on the
weight difference.

\paragraph{Complete prefix and subsequent predictors.}
Fix a translate $j$, a label $\alpha$ and time $s$. Write $m=j+K-1$.
For $i<j$ the log difference vanishes. Finite summation by parts gives
\begin{equation}\label{eq:prefix}
 \sum_{i=j}^m w_i\delta\ell_i
 =w_m\delta Q_m+
   \sum_{a=0}^{K-2}(w_{j+a}-w_{j+a+1})\delta Q_{j+a}.
\end{equation}
The three measures $f,a^+,a^-$ are on source coordinates. Subscripts
denote their prefix projections, and $\Phi$ on two measures denotes
the sum over atoms. If $v$ is a prefix through $m$ ending in the
source word, every continuation is allowed and remains unchanged.
Writing $u_{s,m}$ for the prefix marginal, we have
\[
 a_m^+(v)=c_\alpha u_{s,m}(v),\qquad
 a_m^-(v)=c_\alpha u_{s,m}(Tv),\qquad
 \delta Q_m=\log\frac{a_m^-(v)}{a_m^+(v)} .
\]
A shorter prefix could leave some rate context unspecified. Here
$m-A<j$, so $w_m$ is unchanged. Atom by atom we get
\[
 f_m\delta Q_m=
 \Phi(f_m,a_m^+)-\Phi(f_m,a_m^-)+a_m^--a_m^+,
\]
with the linear terms kept even at zero flow.

For $i>m$ and a pre-jump prefix $v$ through $i-1$, let $F_i$ be the next
letter law under the flow there. The next letter laws under $a^\pm$
are $P_i^+=P_i(\cdot\mid v)$ and $P_i^-=P_i(\cdot\mid Tv)$.
The substitution is entirely within $v$. Since $w_i$ before the
jump is known on this prefix,
\[
 \sum_{\eta_{<i}=v} f w_i\delta\ell_i
 =w_i(v) f_{i-1}(v)
   \{D(F_i\Vert P_i^+)-D(F_i\Vert P_i^-)\}.
\]
Use zero for prefixes of zero flow. This difference need not be
negative under conditioning. The unnormalized chain rule is
\begin{equation}\label{eq:one}
 \Phi(f,a^\pm)=\Phi(f_m,a_m^\pm)
   +\sum_{i>m}\sum_v f_{i-1}(v)D(F_i\Vert P_i^\pm).
\end{equation}
Indeed on a prefix of positive flow the log ratio at the next
site splits into the preceding log ratio and $\log(F_i/P_i^\pm)$.
Summing over that letter leaves the preceding linear mass terms
unchanged. Iteration gives \eqref{eq:one} even for unequal total
masses. A prefix of zero flow contributes just the reference mass
to the projected divergence.

Write $L_m=\sum_v w_m(v)(a_m^-(v)-a_m^+(v))$ over complete
prefixes. Discard the reverse divergences with their nonpositive
coefficients and bound each forward coefficient by $\|w\|_\infty$.
Equation~\eqref{eq:one} then gives the single bound
\[
 \sum_{\eta} f(\eta)\left(w_m\delta Q_m+
               \sum_{i>m}w_i\delta\ell_i\right)-L_m
 \le \|w\|_\infty\Phi(f,a^+).
\]
In particular, even when $i-A$ is a cut affected by the move,
the old $w_i$ was measurable before revealing letter $i$. This
estimate uses conditional means of log increments. It would
fail as an argument for their pointwise absolute values. Summing
and integrating charges $K_+$ once, with no factor of $M$.
The linear terms sum exactly to
\[
 \sum_j\E w_{j+K-1}d_j
 =\sum_j\E (w_{j+K-2}-w_{j+K-1})g_j .
\]
Here we reindexed the target part of $L_m$ by the substitution,
using invariance of the weight under that move. The common endpoint
in the padded list allows summation over labels before differencing.
Moving that endpoint separately for each label could cost order
one after summing over translates. Spatial support kills boundary terms.
Using
\[
 M(w_{i+1}-w_i)=w_x-\eta_{i+1-A}w_h+
           O(\|w\|_{C^{1,1}}/M)
\]
and jointly replacing the potential window and the disjoint
shifted bit yields $-\av{G(r)D_x w}$ after time integration,
up to the stated error. In this and subsequent normalized expressions
bounded offsets of the macroscopic arguments cost $O(1/M)$ off
the discarded block seams.

\paragraph{Incomplete prefixes.}
For $0\le a<K-1$ the exact expansion is
\[
 \delta Q_{j+a}=\sum_{l=0}^a
      \{\ell_{j+l}(T\eta)-\ell_{j+l}(\eta)\}.
\]
Even an unchanged letter inside the word can have a changed predictor.
The weight difference in \eqref{eq:prefix} supplies $1/M$ and a
minus sign. Its derivative and shifted bit are unchanged by this
move. Apply Section~\ref{sec:replace} on the target to the first
log and on the source to the second. Off the seams the move lies
within a block, preserving its count and the preceding blocks.
Thus the two product evaluations use the same $r$ and the same
frozen coefficient. After reindexing target cylinders, the log
difference including the rate has product mean
\[
 c_\alpha\nu_r(u_\alpha)e'(r)s_{\alpha a}.
\]
Indeed the word probabilities agree and changing one product log
contributes $b_{\alpha l}e'(r)$. On pure blocks the expression
is interpreted by continuity. The extra bit in the derivative
is disjoint from the word and gives $D_x w$. Summing over $a$ in
\eqref{eq:current} therefore contributes $+\av{e'(r)J(r)D_xw}$.
Together with the potential term this is exactly the flux in
\eqref{eq:thermo}.

\paragraph{Motion of the weight.}
Only $i-A=j+a$, $0\le a\le K-2$, can contribute. Expand
$\delta w_i=-s_{\alpha a}w_h/M+O(\|w\|_{C^{1,1}}/M^2)$,
evaluating the derivative at the target height. Keep the post-jump
log and use $a^-$ directly. Its tested letter is beyond the
substitution, so its joint product average contributes $e(r)$
times the target word probability. Summing gives $+\av{J(r)e(r)w_h}$.
The absolute log estimate against $f$ controls the Taylor error.
The clipping and flow changes in these last two steps concern
only boundedly many logs per edge, each with a factor $1/M$.
Their costs are included in $\cR_M$. This completes the entropy
inequality.

For occupation the unweighted letter changes paired with the old
weights sum to
$\sum_l b_{\alpha l}w_{j+l}=-\sum_a s_{\alpha a}(w_{j+a+1}-w_{j+a})$.
The same differences give $J D_xw$ and the weight motion gives
$rJw_h$. For the constant observable only weight motion and the
explicit time derivative remain. Finally telescope the ordinary
spatial weight differences and replace their shifted bits to obtain
the last identity. These bounded calculations need no unscaled
divergence charge.

Remove the regularization at fixed size. Each entropy endpoint is
continuous in the marginal by writing the weighted conditional logs
as differences of prefix sums of $z\log z$, using predictability.
Bulk functions of the word are bounded at fixed size and the forward
cost converges as in \eqref{eq:budget}. This gives \eqref{eq:micro}
for the original $W$.
\end{proof}

\begin{remark}
A check on the size and sign of the charge uses just $10\to01$ on a
line. Start with ones to the left of a block boundary and zeros to
the right. The probability of no jump in one scaled time unit is
$e^{-M}$. Under this conditioning all realized logs vanish and
$K_+=1$. Choose a fixed nonnegative spatial test of maximum one
equal to one near the step. Here $G(r)=r$, $q(1)=-1$, $q(0)=0$.
The flux integral tends to $-1$. An extra factor $1/M$ on the
forward charge would violate the inequality.
\end{remark}

\section{Comparison at a contact}\label{sec:contact}

\subsection{Deterministic evolution and its slope}\label{sec:pde}

We allow a closed nontrivial density interval $I=[l,u]\subset[0,1]$
on which $J$ is concave. Suppose $U_0$ is Lipschitz with
$-U_0'\in I$ almost everywhere and constant drop per period.
Use the cost $L$ defined with the maximum restricted to $I$.
Speeds in the infimum can be restricted to
$[J'(u),J'(l)]$. For example above $J'(l)$ the cost has slope
$-l$ and $U_0(x-tz)$ increases by at least $tl$ times the increase
in $z$. The other endpoint is analogous. This proves attainment
and finite dependence. The formula preserves slope bounds and
period drop, and is nonexpansive in uniform distance for equal drops.
Convexity of $L$ bounds the cost of the mean speed by the mean
cost. Splitting a straight segment realizes equality, giving the
semigroup property. Bounded speeds and bounded costs on this speed
interval now give a uniform Lipschitz bound in time.

At an upper contact with a smooth test $\phi$ in the time interior,
the semigroup property gives, for small $h>0$,
\[
 \phi(t,x)-\phi(t-h,x-hz)
 \le U(t,x)-U(t-h,x-hz)\le hL(z).
\]
Division by $h$ and passage to the limit give
$\phi_t+z\phi_x\le L(z)$ for every admissible $z$. At a lower
contact choose an optimal speed for each short step. The second
inequality is then an equality and the first reverses. Compactness
gives the reverse differential inequality for a limiting speed.
The spatial bounds force $p=-\phi_x\in I$ and
$\inf_z(L(z)+pz)=J(p)$, with equality at $J'(p)$. These are the
viscosity inequalities for $U_t=J(-U_x)$, also for the original
flux if it changes curvature outside $I$. At differentiability
points the same short steps give equality. Uniqueness among
Lipschitz lifts of this slope range and drop follows by doubling
variables. Indeed, for a subsolution $V_1$ and supersolution $V_2$
maximize
\[
 V_1(t,x)-V_2(s,y)
 -\frac{(t-s)^2+(x-y)^2}{2\delta}-\frac{\epsilon}{T'-t}
\]
with $0\le t<T'$, $0\le s\le T'$, modulo simultaneous spatial
periods. If the initial maximum difference is exceeded strictly
at a time below $T'$, first take $\epsilon>0$ sufficiently small.
The maximizing $t$ stays away from $T'$ for fixed $\epsilon$,
and the two points coalesce as $\delta\downarrow0$ by bounded
Lipschitz constants. Neither time can then be zero. The identical
spatial test derivatives cancel the fluxes while the time
derivatives differ by $\epsilon/(T'-t)^2>0$, a contradiction.

For clarity we give the entropy interpretation too. When $J$ is
strictly concave, the maximizing density for $L$ is unique, so
$L'$ is its negative by comparison of difference quotients.
For $t>0$ and an optimal origin $y$, the function
$x'\mapsto U_0(y)+tL((x'-y)/t)$ touches $U(t,\cdot)$ from above
at $x$. This uses the original infimum over all speeds, so it holds
even at an endpoint speed. At a point of spatial differentiability
$L'((x-y)/t)=U_x(t,x)$. For a speed in the restricted range the
maximizer for $L$ is the inverse of the strictly decreasing $J'$,
including its endpoint values. Thus
\[
 z=J'(\rho(t,x)),\qquad \rho=-U_x .
\]
For $x_1<x_2$ such origins $y_1,y_2$ must be ordered. If
$y_1>y_2$, interchanging them moves both speeds strictly inside
the interval between the old speeds and preserves their sum.
Strict convexity of $L$ on the restricted speed interval lowers
the total cost, impossible for optimal origins. In particular
\begin{equation}\label{eq:oleinik}
 J'(\rho(t,x_2))-J'(\rho(t,x_1))\le (x_2-x_1)/t .
\end{equation}

The almost everywhere height equation implies
$\rho_t+\partial_x J(\rho)=0$ in distributions. First suppose
$-J''\ge m>0$ on $I$. Inequality \eqref{eq:oleinik} gives
$\partial_x\rho\ge-1/(mt)$ distributionally. For a nonnegative
spatial mollifier, write $\rho_\delta$ for the convolution and
$R_\delta=J(\rho_\delta)-(J(\rho))_\delta\ge0$. On compact positive
time slabs $R_\delta\to0$ in $L^1$. For any smooth convex entropy
$\varphi$ with $q_\varphi'=\varphi'J'$ the mollified equation gives
\[
 \partial_t\varphi(\rho_\delta)+\partial_x q_\varphi(\rho_\delta)
 =\partial_x(\varphi'(\rho_\delta)R_\delta)
   -\varphi''(\rho_\delta)\partial_x\rho_\delta R_\delta .
\]
Time differentiation is legitimate since the spatially smoothed
equation has bounded time derivative at fixed $\delta$. The last
term is bounded above by $\|\varphi''\|_\infty R_\delta/(mt)$.
Passing to the limit gives the entropy inequality.

For strictly concave $J$ with degeneracies, replace $J$ by
$J(r)-r^2/n$. The costs differ uniformly by $O(1/n)$ and the
restricted speeds stay bounded. At every common differentiability
point, subsequential limits of optimal speeds are optimal for $J$
and belong to its restricted range. Uniqueness of the speed there
and strict decrease of $J'$ give convergence of densities.
Pass by bounded convergence in the entropy inequalities, then
approximate $|r-k|$ by smooth convex entropies, normalizing fluxes
at $k$. The initial trace is strong in $L^1$. Indeed at a point
where $U_0'=-p$, uniformly over allowed speeds,
\[
 U_0(x-tz)+tL(z)=U_0(x)+t\{pz+L(z)+o(1)\}.
\]
The unique minimizing speed in the restricted interval is $J'(p)$.
Along any sequence of times decreasing to zero use common spatial
differentiability points and bounded convergence. Affine flux on
$I$ gives a translation directly. The nonaffine analytic concave
fluxes used here are strictly concave since a linear interval would
force affinity throughout.

These inequalities specify the Kružkov solution uniquely. To recall
the contraction argument, test the inequality for $\rho(t,x)$ at
$k=\widetilde\rho(s,y)$ and the one for $\widetilde\rho$ at
$k=\rho(t,x)$, integrate and add. Use a nonnegative test
$\chi((t+s)/2)\zeta_\delta(t-s)\zeta_\delta^{\rm per}(x-y)$
with smooth compactly supported $\chi$ in positive time and
unit-mass mollifiers, periodized in space. The equal relative
fluxes multiply $(\partial_x+\partial_y)$ of the test, which
vanishes. The time derivatives leave only $\chi'$. Translation
continuity in $L^1$ gives
$\int\chi'(t)\|\rho(t)-\widetilde\rho(t)\|_1\dd t\ge0$ in the
limit. The initial trace implies uniqueness up to null sets.
Our fixed-time representative is always the spatial derivative
of the displayed lift. Reflection $H(t,x)\mapsto-H(t,-x)$
preserves the negative slope convention, reverses the current,
and gives the convex case, with reflected lattice cuts.

\subsection{Signs needed at the comparison density}

For $p\in(0,1)$ and any $r\in[0,1]$ put
\begin{equation}\label{eq:tangent}
 \begin{aligned}
 E_p(r)&=e(r)-e(p)-e'(p)(r-p),\\
 Q_p(r)&=q(r)-q(p)-e'(p)(J(r)-J(p)),\\
 C_p(r)&=J(p)+J'(p)(r-p)-J(r),\\
 B_p(r)&=(r-p)Q_p(r)-(J(r)-J(p))E_p(r).
 \end{aligned}
\end{equation}
In $B_p$ the tangent terms cancel. Put $V=\max_{[0,1]}|J'|$.
Integrating $e'-e'(p)$ with and without the factor $J'$ gives
$|Q_p|\le VE_p$. Also $E_p\ge2(r-p)^2$ since $e''\ge4$,
and $|C_p|\le C E_p$ by Taylor's formula. With uniform probability
on the unoriented interval between $p$ and $r$,
\[
 B_p(r)=(r-p)^2\Cov_{[p,r]}(e',J').
\]
This follows by expanding the covariance, including for $r<p$,
and the endpoint logs are integrable. At $p=r$ use zero.
For globally concave $J$, $C_p\ge0$ and $B_p\le0$. For the latter
write twice the covariance as the expectation of the product of
two differences at independent points and use opposite monotonicity.

\begin{proposition}[Reference interval]\label{pr:interval}
Assume cyclic balance and \eqref{eq:energy}. Suppose $J$ is
concave on $I$ and
\begin{equation}\label{eq:signs}
 C_p(r)\ge0,\qquad B_p(r)\le0
 \quad (p\in\operatorname{int}I,\ 0\le r\le1).
\end{equation}
For any reference $U_0$ as in Section~\ref{sec:pde}, set
$\xi=\|H(0)-U_0\|_{\infty,[0,1]}$ and let $\omega$ be the absolute
difference of period drops. Estimate \eqref{eq:main} holds for this
reference with threshold $\xi+C_T(\gamma+\omega)$ computed for
each starting word. The constants may depend on $I$ and are
uniform in the reference. A common vertical translation of the
initial lifts and their evolutions leaves the estimate unchanged.
\end{proposition}

Theorem~\ref{th:main} follows on taking $I=[0,1]$ and the actual
initial lift, using reflection when necessary. The coefficient one
on $\xi$ will also allow repeated comparisons.

\subsection{Graphical localization}\label{sec:graph}

We record a bound used both here and at the later restart. Over
microscopic duration $M$, a chart with a buffer of width $D M$
sites can be coupled to the open line with the same initial
restriction and the same interior proposals. On an observed region
of $O(M)$ sites throughout this time, the failure probability is
at most $C M^C e^{-cM}$ for fixed sufficiently large $D$.
Indeed a discrepancy requires an ordered chain of overlapping
proposal windows leading back to the boundary. A chain from a
given site or cut has at most $C^k$ choices of positions and labels
at length $k$. The expected number of ordered times for a fixed
choice is bounded by $(CM)^k/k!$ by integration over the time
simplex, using factorial moments also for repeated clocks.
Sum from $k\ge c_1 D M$ and use $k!\ge(k/e)^k$, then take a
union over the observed region. This counts possible changes of
current as well as occupation. The initial slopes and current
increments therefore give height agreement up to a single initial
constant. The same summable chain bound constructs the line process
by enlarging finite windows at any fixed time horizon.

\subsection{Choosing a deterministic family of tests}

\begin{proof}[Proof of Proposition~\ref{pr:interval}]
Take a time grid on $[0,T]$ including both endpoints with mesh
at most $1/N$ and $O_T(N)$ points. Use all spatial cuts on the
cover. For a sign $\sigma\in\{-1,1\}$ and each grid point $(t,x)$,
preselect an optimizer $(s,y)$ for
\[
 \max_{0\le s\le T+1,\ y\in\R}
 \{\sigma U(s,y)-P(t,x;s,y)-\beta s\},\qquad
 P=\frac{(t-s)^2+(x-y)^2}{2\gamma}.
\]
For equal drops put $\beta=\gamma$ and $F(x)=0$. In general take
\[
 F(x)=D_1\omega\sqrt{1+x^2},\qquad
 \beta=\gamma+D_2\omega,\qquad D_1>2,\quad D_2>VD_1+1 .
\]
From the optimized value subtract $\sigma H(t,x)+F(x)$, then
maximize over grid points. For zero mismatch one period suffices,
using simultaneous translates of both lifts and optimizers.
Otherwise the maximum exists with $x$ in a fixed bounded interval.
Indeed shifting both spatial arguments by an integer changes the
unpenalized difference by at most $\omega$ per period. Shifting
$x$ back to $[0,1]$ thus costs at most $(|x|+1)\omega$ and saves
at least $D_1\omega(|x|-\sqrt2)$ in $F$. Comparing the inner
maximum to $s=t,y=x$ gives
$|s-t|+|x-y|\le C\gamma$ by the Lipschitz bounds and $\omega\le1$.

At a cut the total proposal rate affecting it is bounded and each
jump changes the unscaled height by a bounded amount. Except on an
event of probability at most $C_T N^{C_T}e^{-c N\gamma^3}$,
oscillation on each mesh interval at every cut is at most
$\kappa\gamma^3$, for any fixed sufficiently small $\kappa>0$.
Also the change from time zero up to $C'\gamma$ is at most
$C''\gamma$ for fixed $C'$ and sufficiently large $C''$.
These assertions follow by a union bound and the Poisson estimate
$\PP(Z\ge n)\le(e\E Z/n)^n$ above the mean. In the first estimate
the means are bounded and $N\gamma^3$ is large.
Choose $C'$ larger than the time displacement constant of the
optimizer plus two.

If the threshold in the proposition is exceeded, the corresponding
sign has maximum at least
$\sup |U-H|-C_T'(\gamma+\omega)$, using $s=t,y=x$ at a nearest
grid point and the oscillation and spatial bounds. At $t\le C'\gamma$
the maximum is at most $\xi+C_T''(\gamma+\omega)$ by the initial
comparison on the bounded interval of representatives, the
short-time estimate and the optimizer displacement. Thus for large
enough threshold constant we have $t>C'\gamma$ and $0<s<T+1$.
At $(s,y)$ the touching slope is $-p_0=-\sigma(x-y)/\gamma$
with $p_0\in I$. The time derivative of the test on $U$ is
$\sigma((s-t)/\gamma+\beta)$. The viscosity inequality, from above
for $\sigma=1$ and below for $\sigma=-1$, gives
\[
 \sigma\{-\sigma(t-s)/\gamma-J(p_0)\}\le-\beta .
\]

Let $R=c_1\gamma^2$, $M=NR$, $t'=t+Ra$, $x'=x+Rb$, with
$-1\le a\le0$, $|b|\le1$. Temporarily subtract the terminal
height at the center and set
\[
 \begin{aligned}
 h_0(a,b)&=(H(t',x')-H(t,x))/R,\\
 \psi_0(a,b)&=-\frac{\sigma}{R}
   \big\{P(t',x';s,y)-P(t,x;s,y)+F(x')-F(x)\big\}\\
 &\hspace{17mm}+\sigma c_2\gamma(1-2a^2-2b^2).
 \end{aligned}
\]
At mesh points test the same $(s,y)$ in the inner optimization
for $(t',x')$. Maximality at $(t,x)$ gives
\[
 \sigma\{H(t',x')-H(t,x)\}
 \ge P(t,x;s,y)-P(t',x';s,y)+F(x)-F(x').
\]
Thus the value of the random maximum cancels and
$\sigma(\psi_0-h_0)\le c_2\gamma(1-2a^2-2b^2)$, with equality
at the center. On the full box the added error is
$O((\kappa\gamma^3+N^{-1})/R)$, since the penalty derivatives
are bounded there. Clip $p_0$ to $[l+c_3\gamma,u-c_3\gamma]$
and call the result $p$. Each derivative of the quadratic terms
deviates from its unperturbed central value by at most
$(c_1+4c_2)\gamma$ and $|F'|\le D_1\omega$. Hence
\begin{equation}\label{eq:strict}
 \sigma(\partial_a\psi_0-J(p))+V|\partial_b\psi_0+p|
 \le-\gamma/2
\end{equation}
if $(1+V)(c_1+4c_2)+2Vc_3<1/2$. Fix such positive constants
and then take $\kappa$ sufficiently small compared with $c_1c_2$.
For small $\gamma_0$ and large $C_0$ the signed deficit is
$\le-c_2\gamma/3$ on $a\le-9/10$ or $|b|\ge9/10$, and equals
$c_2\gamma$ at the center. Indeed $1-2(9/10)^2<-1/2$.
Rounding or shifting the sampled height by $A$ sites costs at most
$O((1+A)/M)=o(\gamma)$ uniformly in the stated range.

\paragraph{Changing the height origin.}
The subtraction in $h_0$ involves the future. To obtain a predictable
test, consider each deterministic grid candidate separately, before
imposing maximality. Under the original law fix the history through
$t-R$. Put
\[
 h(a,b)=\frac{H(t',x')-H(t-R,x)}{R},\qquad
 z=\frac{H(t,x)-H(t-R,x)}{R}.
\]
Then $h=h_0+z$. To preserve $\sigma(\psi_0-h_0)$ we must add $z$
to the barrier for either sign. Given the history, the number of
proposals at the cut over the next $M$ microscopic time units
has mean at most $CM$. Thus $|z|\le C'$ off a tail $Ce^{-cM}$,
and $Mz$ is integral. For each deterministic
$z'\in[-C',C']\cap M^{-1}\Z$ take $\psi=\psi_0+z'$ and form
the local event
\[
 \begin{cases}
 \sigma(\psi-h)\le-c_2\gamma/3 &\text{on the bottom and side strips above},\\
 \sigma(\psi-h)\ge c_2\gamma/2 &\text{at }(0,0).
 \end{cases}
\]
Outside the tail, each relevant contact lies in this union by
taking $z'=z$. We impose neither maximality nor the equality
$z'=z$ in a local event. Each of the $O(1+M)$ tests is fixed
before observing the new proposals.

Take a line with a sufficiently wide fixed buffer in units of $M$,
injective on the ring for small enough $\gamma_0$. In local time
the generator multiplier is $NR=M$. Start at the row from the
fixed history and choose the line prefix constant to make the
initial central height zero. It is deterministic given the history
and the line height is bounded on every path by the scaled length.
In fact, if the center cut is numbered zero on the line,
$C_*=M^{-1}\sum_{i\le0}\eta_i(-1)$ in local coordinates.
It depends only on the fixed initial row. By
Section~\ref{sec:graph}, for each $z'$ the conditional ring
probability is at most the corresponding line probability plus
$CM^C e^{-cM}$. This comparison uses the original proposal law.
We can now condition solely on the line event.

\paragraph{A single weight at the contact.}
Suppose the line event has probability at least $\exp(-M\lambda_0)$
where $\lambda_0=c_0\gamma^6$, $0<c_0\le1$. Use its conditional
law. Set $d=\sigma(\psi-h)$, regarding $h$ as the height argument,
and take $w=\chi(b)d_+^2$. Here $0\le\chi\le1$ is smooth, equals
one on $|b|\le 9/10$, is compactly supported in $(-1,1)$ and
varies strictly inside the side strips. The $C^{1,1}$ norm is
bounded uniformly, including for the enumerated origins. After
the fixed sampling shift, derivatives of $\chi$ still multiply
zero on the event, and the initial weight is zero.

For $\sigma=1$ combine \eqref{eq:micro} with mass coefficient
$-e'(p)$, scalar time coefficient $pe'(p)-e(p)$ and scalar space
coefficient $e'(p)J(p)-q(p)$. The terminal expression is
\[
 M^{-1}\sum_i\E w_i\{\ell_i-e'(p)\eta_i+pe'(p)-e(p)\}
 =M^{-1}\sum_i\E w_i D(P_i\Vert\Ber(p))\ge0,
\]
by conditioning on the strict past. The integrated expression is
$E_p D_a w+Q_p D_b w$ in the notation of \eqref{eq:micro}.
Add $\alpha\gamma$ times the scalar identity for the same weight
transported at speed $J'(p)$, that is, the time identity plus
$J'(p)$ times the spatial one. Take $\alpha>0$ fixed small enough
that $\alpha C_p\le E_p/4$ everywhere. Where $d>0$, after taking
out $2\chi d_+$ the total integrand becomes
\[
 \begin{aligned}
 &E_p(\psi_a-J(p))+Q_p(\psi_b+p)+B_p\\
 &\qquad+\alpha\gamma\{\psi_a-J(p)+J'(p)(\psi_b+p)+C_p\}\\
 &\quad\le -\gamma E_p/2+B_p+\alpha\gamma(-\gamma/2+C_p)
 \le -\gamma E_p/4-\alpha\gamma^2/2 .
 \end{aligned}
\]
Indeed $D_b d=\psi_b+r$ and $D_a d=\psi_a-J(r)$. In the first
line, separating the values at $p$ leaves
$(r-p)Q_p-(J(r)-J(p))E_p=B_p$. In the transport term the
corresponding remainder is $C_p$.
This uses \eqref{eq:signs} and \eqref{eq:strict} before any
averaging in $r$. For $\sigma=-1$ use just the transported scalar
identity multiplied by $\alpha\gamma$. The expression in braces
with reversed sign is at most $-\gamma/2-C_p$.
Thus for either sign
\begin{equation}\label{eq:contr}
 \alpha\gamma\,\cU_w^1(0)
 \le C\{\lambda_0+\log(2/\gamma)\cR_M\}.
\end{equation}
Only the entropy term pays the unsuppressed charge in
\eqref{eq:micro}. The tangent coefficients cost at most a logarithm
by clipping. There are no derivatives of $p$.

At terminal local time zero, spatial Lipschitz bounds force
$d_+\ge c\gamma$ on an interval of length $c\gamma$ around the
center, including the sampling shift for large $M\gamma$. The left
side of \eqref{eq:contr} is at least $c'\gamma^4$. But
$M\ge c_1 C_0\gamma^{-35}$, so
$\log(2/\gamma)\cR_M=o(\gamma^5)$ since $35/6>5$, and
$\lambda_0=o(\gamma^4)$. The little-oh estimates are uniform by
eventual decrease of $\cR_M$. Decreasing $\gamma_0$ and enlarging
$C_0$ gives a contradiction throughout the claimed range.

For each eligible grid point and sign, conditional on its bottom
history, the probability of the local union including the offset
tail is therefore at most
\[
 Ce^{-cM}+C(1+M)\big(e^{-M\lambda_0}+CM^C e^{-cM}\big).
\]
Integrate over that history and sum over the two signs and
$O_T(N^2)$ grid points in the bounded interval of representatives.
Adding the mesh and short-time errors suffices, since
$M\lambda_0=c_1c_0N\gamma^8$ and the proposal and chain exponents
dominate this scale. This proves the proposition and hence
Theorem~\ref{th:main}.
\end{proof}

\subsection{Observation windows and empirical density}\label{sec:windows}

On any fixed bounded line window and bounded Euler time interval
one obtains the same estimate by periodizing a larger interval
with a sufficiently wide buffer. The speed bound for the formula
and Section~\ref{sec:graph} give the two localizations. For period
$n$ sites with $n/N$ bounded above and below by positive constants,
write $L_*=n/N$. In coordinates scaled by $N$ the height
is $L_*H_{\rm unit}(t/L_*,x/L_*)$ up to the chosen origin,
since $n(t/L_*)=Nt$. The same change of variables applies to
the deterministic formula. Only constants change in the bound.
Use the actual lift on the enlarged
interval, or include the error and period-drop discrepancy of an
external reference there. Agreement of increments gives a density
consequence on both geometries. The difference of the normalized
occupation count of any interval and the integral of $-U_x$ there
is bounded by twice the height error plus $O(1/N)$ from rounding.
Approximation by step functions gives weak empirical convergence
when the reference is fixed and the preparation errors vanish.
No rate of preparation is implicit in weak convergence.

\section{Local equilibrium at an exact positive time}\label{sec:exact}

The height estimate controls counts and the integrated current.
To recover local statistics we use strict separation by the tangent
to the flux and a one-sided bound on the change of entropy. For
simple exclusion the combination of integrated jumps, block
identification and transfer from earlier times is developed in
Kosygina \cite[Lemma 3.1, Lemmas 4.1--4.3, \S5 and Appendix A]{Kos}.
Her Theorem 3.2 uses a count-conditioned reference and, in the
asymmetric case, an interior hypothesis. We give the estimates
for our cell products and conditioning events explicitly.

\begin{theorem}\label{th:kl}
In Theorem~\ref{th:main} suppose $J$ is nonaffine. Set
$d=\deg J-1$, or take $d=1$ under uniform strict curvature.
Let $\epsilon=N^{-1/40}$, $\ell=\epsilon^{1/4}$, and partition the
period into deterministic cut-aligned cells of lengths comparable
to $\ell$. For each $t>0$ let $p_i$ be the mean of $\rho(t)=-U_x(t)$
in the cell containing the site interval $((i-1)/N,i/N]$ and put
\[
 \widehat p_i=\min(1-N^{-1},\max(N^{-1},p_i)),\qquad
 \Pi_t=\bigotimes_i\Ber(\widehat p_i).
\]
For $0<t_0\le t\le T$, every deterministic initial word and every
event $F$ with $\PP_\eta(F)\ge e^{-\sqrt N}$, one has
\begin{equation}\label{eq:kl}
 \frac1N D\big(\cL_\eta(X(Nt)\mid F)\Vert\Pi_t\big)
 \le C N^{-\nu},\qquad 0<\nu<\frac{1}{320d(d+1)} .
\end{equation}
The constant is uniform in the word, event and time. It may depend
on $t_0,T,\nu$ and cell comparability constants.
\end{theorem}

\begin{proof}
By reflection treat the concave case. Put $\alpha=1/d$.
For $v<w$ in $[0,1]$,
\begin{equation}\label{eq:curv}
 J'(v)-J'(w)\ge c(w-v)^d,\qquad
 C_p(r)\ge c'|r-p|^{d+1}.
\end{equation}
For the first inequality, remove intervals of radius $\kappa(w-v)$ around
the finitely many zeros of $-J''$ in $[0,1]$ with $\kappa$ fixed
small. At least half the interval remains. On it the real zero
factors with multiplicity give a lower bound $c(w-v)^{d-1}$,
since the other factors are bounded away from zero. Integrate,
then integrate the resulting derivative bound from $p$ towards
$r$ for the tangent estimate. Uniform curvature gives the version
with $d=1$ immediately.

From \eqref{eq:oleinik} we have
$(\rho(t,x)-\rho(t,x+z))_+\le C(z/t)^\alpha$
for $z>0$ and almost every $x$. Periodicity doubles the integrated
one-sided bound to give the $L^1$ translation modulus. Write
$p(s)$ for the piecewise constant cell averages at time $s$.
Averaging the translation bound within cells and using the
time Lipschitz estimate at their endpoints gives, for $s,t\ge t_0/2$,
\begin{equation}\label{eq:mod}
 \|\rho(s)-p(s)\|_1\le C\ell^\alpha,\qquad
 \|p(s)-p(t)\|_\infty\le C|s-t|/\ell .
\end{equation}
For the first bound, each cell double integral is divided by its
length, and the sum is bounded by $C/\ell$ times the integral of
the translation modulus over $|z|\le C\ell$.

Use $W=\PP_\eta(\cdot\mid F)$ projected to the needed paths.
Its entropy cost is at most $\sqrt N$. The expected uniform height
error under $W$ is $O(\epsilon)$. On the failure set of
\eqref{eq:main} use Cauchy--Schwarz under the original law and
divide by $\PP_\eta(F)$. Even the total number of proposed jumps
on the slab has second moment polynomial in $N$. The remainder
is bounded by a polynomial times
$\exp(\sqrt N-cN^{4/5}/2)$ since $N\epsilon^8=N^{4/5}$.

Let $h=\epsilon^{1/2}$, $p=p(t)$ and take $N$ large so
$t-h\ge t_0/2$. Use small blocks of size comparable to
$B=N^{1/3}$ as in \eqref{eq:block} on the ring. An overbar denotes
expectation under $W$, normalized spatial sum and
$h^{-1}\int_{t-h}^t\dd s$. For a cell $I'$ let $p_{I'}(t)$ be
its terminal density and let $L_s=\|H(s)-U(s)\|_{\infty,[0,1]}$.
The two endpoint heights give its count. Replacing occupations
by block means changes this count only in the two possible partial
blocks, so
\[
 \left|\frac1N\sum_{i/N\in I'}(r_i(s)-p_{I'}(t))\right|
 \le 2L_s+C|t-s|+CB/N ,
\]
where we take cells open on the left and closed on the right.
Multiply by the constant $J'(p_{I'}(t))$ on each cell, sum the
absolute bounds over $O(1/\ell)$ cells and average. This gives
\[
 |\overline{J'(p)(r-p)}|
 \le C\left(\frac{\epsilon+h}{\ell}+\frac{B}{N\ell}\right).
\]

For the nonlinear term consider the mean lift
$N^{-1}\sum_{i=1}^N H(s,i/N)$. Each jump changes it by
$\Delta_\alpha/N^2$, including windows crossing the period seam.
Its expected change under $W$ over the last slab is therefore
$N^{-1}\int_{t-h}^t\sum f\Delta_\alpha\dd s$.
Change $f$ to $a^+$ and use bounded-window replacement from
Section~\ref{sec:replace} on the ring. The integrated error is
$O(\cR_N)$ before division by $h$. The deterministic mean lift
changes by the integral of $J(\rho)$ by absolute continuity and
the almost everywhere equation. Riemann sums at both endpoints
cost $O(1/N)$ by spatial Lipschitz continuity. Thus
\[
 \left|\overline{J(r)}-\frac1h\int_{t-h}^t\int_0^1
                       J(\rho(s,x))\dd x\dd s\right|
 \le C(\epsilon+\cR_N)/h .
\]
No cyclic version of the predictor test is required. By
\eqref{eq:mod} the deterministic integrand $J(\rho(s))$ differs
from $J(p(t))$ in $L^1$ by at most $C(\ell^\alpha+h/\ell)$.
Thus we control the constant, linear and nonlinear terms in
$\overline{C_p(r)}$ with the same terminal $p$. By \eqref{eq:curv},
\begin{equation}\label{eq:moment}
 \begin{aligned}
 \overline{|r-p|^{d+1}}&\le C\overline{C_p(r)}\\
 &\le C\left(\ell^\alpha+\frac{\epsilon+h}{\ell}
        +\frac B{N\ell}+\frac{\epsilon+\cR_N}h\right)
 \le C\epsilon^{\alpha/4}.
 \end{aligned}
\end{equation}

It remains to transfer entropy to $t$. Write $S_N(s)=S(u_s)/N$.
By \eqref{eq:budget} on the ring,
$S_N(t)\le S_N(s)+N^{-1/2}$ for any $s$ in the slab.
At time $s$ the full Shannon entropy is bounded below by the
sum of block entropies given their exterior and count. Indeed in
the chain rule we can add conditioning variables to each history.
These conditional entropies are the expected log slice sizes minus
$a_D(s)$. The binomial mode bound gives
\[
 \log\binom{|D|}{|D|r}\ge-|D|e(r)-\log(|D|+1).
\]
Average this lower bound for Shannon entropy over the slab and
reverse sign for $S_N$. By the one-sided time bound this gives
\[
 S_N(t)\le\overline{e(r)}+D_0/h+N^{-1/2},
\]
with $D_0$ from \eqref{eq:block} on the slab. The endpoint logs
belong to $L^2$, so $e$ is globally $1/2$-Hölder. Consequently
$\overline{|e(r)-e(p)|}\le
C(\overline{|r-p|^{d+1}})^{1/(2(d+1))}$, and \eqref{eq:moment}
gives
\[
 S_N(t)\le\int_0^1 e(p)\dd x+
 C\left(\epsilon^{\alpha/(8(d+1))}
   +\frac{N^{-1/3}\log(2N)}h+N^{-1/2}\right).
\]
For the cross entropy against $\Pi_t$, replace terminal cell
counts by their deterministic values. The error in the normalized
sum is at most $C(\epsilon/\ell)\log N$ by the two height errors
per cell and the clipped log odds. The remaining sum equals
\[
 -\int_0^1 e(p)\dd x+
 \frac1N\sum_i D(\Ber(p_i)\Vert\Ber(\widehat p_i)).
\]
Each divergence is at most $-\log(1-1/N)$ by convexity on each
clipped interval, including pure cells. Addition proves
\eqref{eq:kl}. Both uses of a last-slab integrated error have
paid the factor $1/h$.
\end{proof}

\paragraph{External preparations.}
The same proof applies to Proposition~\ref{pr:interval} if
\eqref{eq:curv} holds for $v,w$ in $I$ and for $p\in I$ against
\emph{all} block densities $r$. Use
$\delta_N=N^{-1/40}+\xi+\omega$ in place of $\epsilon$ in
$\ell,h$ and the error estimates, assuming $\delta_N\to0$.
Clipping at distance $b_N\in(0,1/2)$ from the pure states replaces
the cross-entropy error by
$C((\delta_N/\ell)|\log b_N|+b_N)$. Thus $b_N=N^{-1}$ gives a
power for polynomially small preparation errors, with the rate
in \eqref{eq:kl} unchanged if $\xi+\omega=O(N^{-1/40})$.
For arbitrarily slow convergence take $b_N=\delta_N$ for large
$N$. This gives vanishing specific entropy without a prescribed
power.

\begin{corollary}[Window tests and concentration]\label{co:windows}
Under Theorem~\ref{th:kl} the spatial mean total variation distance
of the conditional length-$m$ window laws from the corresponding
marginals of $\Pi_t$ is at most $C\sqrt{mN^{-\nu}}$ for $1\le m\le N$.
For fixed $m$, a function $f$ of $m$ bits with $|f|\le1$ and
deterministic $|a_i|\le1$, define
\[
 Z(t)=\frac1N\sum_i a_i f(\eta_i(t),\ldots,\eta_{i+m-1}(t)),\qquad
 z(t)=\sum_i a_i\int_{(i-1)/N}^{i/N}\E_{\nu_{\rho(t,x)}} f\dd x .
\]
Then $\PP_\eta\{|Z(t)-z(t)|> C_m N^{-\nu/2}\}\le2e^{-\sqrt N}$.
For weights independent of time there is also the bound
\[
 \PP_\eta\!\left\{\sup_{t_0\le t\le T}|Z(t)-z(t)|
       >C'_m N^{-\nu/2}\right\}\le C_T N^3e^{-\sqrt N}.
\]
\end{corollary}
\begin{proof}
Color cyclic windows by at most $2m$ classes using the overlap
graph of degree at most $2m-2$. Windows within a class are
disjoint. Write $\mu_i,\Pi_i$ for the two window laws at $i$.
By the chain rule against a product, the sum of the divergences
in any one class is at most the full divergence. Thus
\[
 \left(\frac1N\sum_i\|\mu_i-\Pi_i\|_{\TV}\right)^2
 \le\frac1{2N}\sum_i D(\mu_i\Vert\Pi_i)
 \le C m N^{-\nu}.
\]
For fixed $m$, crossing
a cell boundary affects a fraction $O(m/(N\ell))$. Elsewhere
couple product bits by common uniforms. The mean error for replacing
clipped cell means by $\rho(t,x)$ integrated over site intervals
is $O_m(N^{-1}+\ell^\alpha)$ by \eqref{eq:mod}. These errors fit
the claimed conditional mean bound. If either one-sided deviation
had probability at least $e^{-\sqrt N}$, conditioning on it would
contradict that bound with a sufficiently large $C_m$.

For a time grid of mesh $N^{-3}$ in Euler units, the microscopic
duration per interval is at most $N^{-2}$. Thus the mean number
of proposals on the ring per interval is $O(N^{-1})$. Each proposal changes $Z$ by
$O_m(N^{-1})$. The probability of more than $\lceil\sqrt N\rceil$
proposals in any interval is at most $C N^3 e^{-c\sqrt N\log N}$.
For $z$ use the deterministic cell approximation at the two
times and \eqref{eq:mod}, costing $O_m(\ell^\alpha+N^{-3}/\ell)$.
The grid union bound completes the proof.
\end{proof}

\paragraph{Compact line windows.}
The specific entropy estimate also holds on a fixed bounded line
interval of positive length, with divergence divided by $N$ and
reference cells extending into a buffer if needed. To see this,
use the periodic extension of Section~\ref{sec:windows}
with $n$ sites, $n/N$ bounded and larger than one, chosen to
contain both the graphical buffer and the deterministic dependence
region through time $T$. Use common cells throughout the observed
interval and match the endpoint cells in the buffer. The reference
densities agree there by the speed bound. The proof on the ring
applies to its projected conditional path law, of entropy at most
$\sqrt N$ and density bounded by $1/\PP_\eta(F)$ against the
original ring law. These are the only properties of the conditioning
used in the proof. Scales for $n$ and $N$ are comparable, and using
clipping at $1/N$ costs $O(1/N)$ in the same cross-entropy estimate.
Restrict the resulting divergence to the observed sites by data
processing. In the conditional coupling, the two restricted rows
disagree with probability at most $q=C e^{-cN+\sqrt N}$ for large
$N$. Their Shannon entropies differ by at most
$-e(q)+C Nq$, by conditioning on disagreement and bounding the
number of possible words. Their cross entropies differ by at most
$C Nq\log N$ by clipping. These errors preserve the power.

\paragraph{Limitations.}
Specific entropy permits a small set of exceptional sites. The
corollary assigns no point value to $\rho$ at a shock. Even the
whole row need not approach its product in total variation. For
example, start with alternating bits on an even ring and use cells
containing even numbers of sites. The deterministic lift drops by
$1/N$ every $2/N$ units of space at all times by translation
invariance of the formula. Thus $\Pi_t$ is fair product. Its mass
on the conserved count $N/2$ is $2^{-N}\binom{N}{N/2}=O(N^{-1/2})$
by Stirling's formula, so the full total variation tends to one.
The nonaffine hypothesis also has
content. For symmetric nearest-neighbor stirring, take alternating
pure runs of length $N^{3/4}$ along a subsequence with an even
number of such runs. Each label has displacement of mean absolute
value $O(\sqrt N)$ by the walk variance on the lifted ring.
Summing crossing probabilities over distances from each boundary
bounds the expected fraction of changed sites by $O(N^{-1/4})$.
Thus the mean adjacent product stays near $1/2$. The current is
zero and the deterministic cell densities tend uniformly to $1/2$,
predicting adjacent product $1/4$.

\section{Two sufficient ranges for a nonconcave current}\label{sec:ranges}

Return to the two jumps of Section~\ref{sec:main} with both rates
one. Throughout this section and Sections~\ref{sec:cut} and
\ref{sec:restart},
\[
 J(r)=(1-r)(r+3r^3),\quad G(r)=r+r^3,\quad q=e'J-G .
\]
The inflection densities are $1/6$ and $1/3$.

\begin{theorem}\label{th:ranges}
Proposition~\ref{pr:interval} applies with either one of
\[
 I_{\rm low}=[0,\,1/4-1/\sqrt{24}],\qquad
 I_{\rm high}=[1/4+\sqrt{13/272},\,1].
\]
All reference densities must belong to the same interval. The
microscopic initial words are arbitrary, with the discrepancy
terms of Proposition~\ref{pr:interval}. In each case the
external-preparation conclusions of Section~\ref{sec:exact} hold
with $d=1$. The bounds are sufficient and we make no assertion
of optimality.
\end{theorem}

For instance, a half-filled reference with densities $12/25$ and
$13/25$ on equal half periods lies in $I_{\rm high}$. The upward
step has a shock of speed $468/625$ until interaction, by taking
the secant slope of $J$. A microscopic block may still have
density $1/6$. The chord from $12/25$ to $1/6$ exceeds $J$ at
$9/50$ by $143/1875000$ by direct substitution. This illustrates
why the averaging in the sign of $B_p$ matters.

\begin{proof}
Write $t=p-1/4$ and $x=r-p$ in this proof. Polynomial division gives
\begin{equation}\label{eq:D}
 D_p(r):=-C_p(r)=x^2(1/8-18t^2-12tx-3x^2).
\end{equation}
The maximum of the factor in parentheses over real $x$ is
$1/8-6t^2$, uniformly negative for both ranges. This proves
the quadratic tangent bound against all $r$, and by letting
$x\to0$ also uniform negative curvature on the reference range.

For $0<p<1$, $x\ne0$, write
$C(y)=J(p)+y(J(r)-J(p))$. From \eqref{eq:tangent} and
$q'=e'J'$,
\[
 B_p(r)=x^2\int_0^1 e''(p+xy)\{C(y)-J(p+xy)\}\dd y .
\]
Indeed the first integration is $-x$ times the integral of $e'$
against the derivative of the chord error. Integration by parts
kills the endpoint terms, since linear vanishing dominates the
logarithm. This works for both signs of $x$. The chord error is
\[
 x^2y(1-y)
 \{1/8-18t^2-12t(1+y)x-3(1+y+y^2)x^2\}.
\]
Set $W=\int_0^1 y(1-y)e''(p+xy)\dd y$ and let $\mu,v$ be the
first and second moments of the probability density
$y(1-y)e''(p+xy)/W$. Completing the square gives
\begin{equation}\label{eq:momentratio}
 \begin{aligned}
 \frac{B_p(r)}{x^4 W}
 &=1/8-18t^2-12t(1+\mu)x-3(1+\mu+v)x^2\\
 &\le 1/8-\left(18-12\frac{(1+\mu)^2}{1+\mu+v}\right)t^2 .
 \end{aligned}
\end{equation}

We detail the moment bounds since the second interval extends
below half filling. With $e''(u)=1/u+1/(1-u)$, the functions
$(1-y)e''(p+xy)$ and $ye''(p+xy)$ are respectively nonincreasing
and nondecreasing, term by term. Compare the normalized density
with $2y$ and $2(1-y)$ by these likelihood ratios. A decreasing
ratio lowers the mean by the covariance sign for oppositely
ordered functions. Thus $1/3\le\mu\le2/3$. Reweight the law by
$1-y$ and compare with $6y(1-y)$ by the same decreasing ratio.
Its new mean is at most $1/2$, giving $v\ge(3\mu-1)/2$.

Under the symmetric density $6y(1-y)$ the second moment about
$1/2$ is $1/20$. Symmetrizing the extra weight $e''(p+xy)$
about $1/2$ does not change the reweighted second moment about
that point. The symmetrized weight is increasing in $|y-1/2|$
by convexity. The covariance sign therefore gives
$v-\mu+1/4\ge1/20$, or $v\ge\mu-1/5$. These integrals remain
finite for pure $r$.

For $1/3\le\mu\le3/5$ bound the ratio in
\eqref{eq:momentratio} by $(1+\mu)^2/(4/5+2\mu)$.
For $3/5\le\mu\le2/3$ use $(1+\mu)^2/(1/2+5\mu/2)$.
The derivative of $(1+\mu)^2/(A+B\mu)$ has the sign of
$2A-B+B\mu$ for positive $A,B$. Both bounds are increasing on
their indicated intervals and they agree at $3/5$. The second
gives $50/39$ at $2/3$. Thus the coefficient of $t^2$ subtracted
in \eqref{eq:momentratio} is at least $18-12(50/39)=34/13$.
This proves $B_p\le0$ when $t^2\ge13/272$, as in the high range.

For the low range $t<0$ and $t^2\ge1/24$. When $x<0$ every
term after grouping the constant $1/8-18t^2$ in the first line
of \eqref{eq:momentratio} is nonpositive. For $x>0$ and
$p+r\le1$, pair $y$ with $1-y$. For $y\le1/2$ the argument
$p+xy$ is at least as far from $1/2$ as $p+x(1-y)$ is, hence
its $e''$ is at least as large. Thus $\mu\le1/2$, and the
first ratio bound improves to $5/4$. Now $18-12(5/4)=3$, which
gives the required sign at $t^2\ge1/24$. In the remaining case $p+r>1$,
$x>1-2p\ge-4t$, so the quadratic term dominates the positive
linear term even before integration since $1+y+y^2\ge1+y$. This proves
\eqref{eq:signs}. The expression for $B_p$ without tangent terms
extends continuously to $p=0,1$.
\end{proof}

\section{A longer time scale near a constant state}\label{sec:long}

An iteration illustrates the role of the preparation error in
Proposition~\ref{pr:interval}. Nonlinear perturbations on longer
scales occur, for example, in Sepp\"al\"ainen's stick model
\cite[Theorems 2 and 4]{Sep} and in the smooth regime of
T\'oth and Valk\'o \cite[main theorem, p.~10]{TV}. We use the
comparison across shocks.

\begin{corollary}\label{co:burgers}
Suppose the concave comparison of Proposition~\ref{pr:interval}
holds on $I$, $p_0$ is interior to $I$ and $J''(p_0)<0$.
Let $v_0$ be bounded and periodic of period one, $a=N^{-b}$
with $0<b<1/80$, and assume the initial height differs by $o(a)$
uniformly on a period from the negative primitive of $p_0+av_0$
anchored at zero. Write $\rho_N(t,x)=\eta_i(t)$ on the $i$th
site interval. Then, for each smooth periodic spatial test, the
integrals against
\[
 \frac{\rho_N(s/a,x+J'(p_0)s/a)-p_0}{a}
\]
converge in probability, uniformly on bounded intervals of $s$,
to those against the entropy solution with input $v_0$ and flux
$J''(p_0)v^2/2$. The microscopic time is $Ns/a=N^{1+b}s$.
\end{corollary}
\begin{proof}
The difference of the period drops is $o(a)$. Add an $o(1)$
constant to $v_0$ to make the reference drop exact. The resulting
initial primitive error is still $o(a)$. The deterministic lift
can be written
\[
 -p_0x+J(p_0)t+a W_a(at,x-J'(p_0)t),\qquad
 F_a(v)=\frac{J(p_0+av)-J(p_0)-aJ'(p_0)v}{a^2},
\]
where $(W_a)_s=F_a(-(W_a)_x)$ and $W_a(0)$ is the adjusted
negative primitive in the perturbation variable. This follows
by changing variables in the viscosity tests. The slopes remain
in a fixed bounded range in that variable. On this range $F_a$
differs uniformly from the quadratic flux by $O(a)$ by Taylor's
formula. Taking maxima on the same density range changes the
costs by at most this error, and taking infima changes the
heights by $O(a)$ on compact $s$ intervals. Restriction to this
range preserves the solution by the slope bounds and uniqueness.
The small initial change of mean also costs $o(1)$ on the
bounded dependence interval for a period.

Restart at deterministic unit Euler times up to $s/a$, using
fresh proposals under the original law. The deterministic
reference evolves by the semigroup and retains its slope range
and exact drop. Conditional on each row, the comparison adds at
most $C N^{-1/40}$ to the previous uniform error outside the
exception of \eqref{eq:main}. Sum these probabilities over
$O(1/a)$ intervals. The error of the two lifts is periodic by
the exact drop adjustment, so the growing translation of the frame
does not amplify it. After dividing heights by $a$, the accumulated
error is $o(1)+O(N^{-1/40}/a^2)=o(1)$. For a smooth test $f$
and a primitive error $V$ in this frame, integration by parts
bounds the test error by
$\|f'\|_1\|V\|_{\infty,[0,1]}+|f(0)|\,|V(1)-V(0)|$.
The second term includes the $o(1)$ adjustment of mean. This
proves the stated convergence.
\end{proof}

\section{An exponential comparison at a moving cut}\label{sec:cut}

We now work at the two unit rates, outside the scope of
Theorem~\ref{th:ranges} for the front of interest. In this section
$T$ denotes \emph{microscopic} elapsed time and currents and heights
are in particle units. Let $\cJ_i(T)$ be the integrated current
across the cut after site $i$. On the line start with independent
bits of parameter $a$ on $i\le0$ and $b$ on $i>0$, $0<a<b<1$.
For integer $j$ put
\[
 Y_T(j)=\cJ_j(T)-\sum_{i=1}^j X_i(0),
\]
where the sum is oriented, equal to $-\sum_{i=j+1}^0 X_i(0)$
when $j<0$. This is the height at the final cut minus the initial
height at cut zero. Write $[f]=f(b)-f(a)$ for jumps of functions
of the density. The chord speed and intercept are
\[
 s=\frac{[J]}{b-a},\qquad c=J(a)-sa .
\]

\begin{theorem}\label{th:cut}
For $a=1/10$ and $b=1/4$ there are $C,c_*>0$ such that
\[
 \PP_{a,b}\{Y_T(\lfloor sT\rfloor)\ge(c-4\cdot10^{-7})T\}
 \le C e^{-c_* T}.
\]
\end{theorem}

The continuous profile $\min\{-ax+tJ(a),-bx+tJ(b)\}$ has height
$ct$ on $x=st$. Its thermodynamic entropy production is
$[q]-s[e]$ times $\dd t\,\delta_{x=st}$. Indeed integration by
parts in the two half-planes gives precisely the flux jump minus
the speed times the entropy jump. A height-dependent test in
\eqref{eq:micro} multiplies this measure by the common trace of
the test, since the height is continuous. The scalar identities
hold by the chain rule and mass by Rankine--Hugoniot. We will see
that this production is negative, whereas the absolute-value
entropy at a suitable level has positive production. Such a
single-entropy ambiguity for a nonconvex flux is the mechanism
of Panov \cite[Remark 2, p.~117 of the original]{Panov}. A
microscopic estimate beyond that entropy sign is needed here.

\subsection{Comparison on the full cube}

Use a finite ring. Let $G_{\rm mic}$ be the actual generator and
$R_d,L_d$ the generators of clocks of rate one per occupied origin
attempting the first vacancy within $d$ sites to the right or
left, respectively. Put
\[
 S=R_2+L_2,\qquad Q=G_{\rm mic}+S=R_1+R_3+L_2 .
\]
Indeed $R_3$ includes distances one, two and three, and $R_2$
includes one and two. Each directed distance balances separately
by the product difference of Section~\ref{sec:main}. All homogeneous
products are invariant. The maps for the cutoffs preserve occupation
order. From a common particle a successful upper move finds a
vacancy also available below or a nearer vacancy is available below.
In the latter case the nearer target is occupied above. If only
the lower move succeeds its target is occupied above as well.
An extra upper particle moves from a site empty below. These
observations prove monotonicity of $Q$ on the full cube.

For $0<k<1$ and $0<r<1$ define
\[
 \begin{aligned}
 h_k(r)&=\one_{\{r>k\}}D(\Ber(r)\Vert\Ber(k)), &
 \Psi(r)&=6(e(r)+\log 2)+h_k(r),\\
 A(r)&=\Psi'(r), &
 C_\Psi(r)&=\Psi(r)-rA(r).
 \end{aligned}
\]
The derivative extends continuously through $k$. Let
$q_\Psi'=A J'$ on $(0,1)$, with arbitrary additive constant. We
will use ordered exponential tests, related to the restricted
variational divergences in Birrell et al.\
\cite[Theorem 2.15, (23)]{Birrell}. The reversible pair cost
below is also the zero-current flow cost in Bertini, Faggionato
and Gabrielli \cite[Theorem 6.1 and proof]{BFG}. We derive both
needed inequalities directly.

\begin{lemma}\label{le:end}
Take deterministic interior parameter vectors $r^0,r^1$ on the
ring. Write $\Pi^0=\bigotimes_i\Ber(r_i^0)$.
For any path law $W$ with finite entropy $K_{\rm all}$ against
the actual evolution from $\Pi^0$,
\begin{equation}\label{eq:end}
 \begin{aligned}
 \E_W\sum_i\big\{&A(r_i^1)X_i(T)+C_\Psi(r_i^1)\\
                 &-A(r_i^0)X_i(0)-C_\Psi(r_i^0)\big\}
 \le 37K_{\rm all}.
 \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
Let $\mu_u$ be the marginal at time $u$, $H_u=D(\mu_u\Vert\nu_{1/2})$,
$K_0=D(\mu_0\Vert\Pi^0)$ and $K=K_{\rm all}-K_0$. For any increasing
terminal function $h$ on the cube set
$z_u=\log P^Q_{T-u}\exp h$, with $P^Q$ the semigroup of $Q$.
Then $z_0$ is increasing and $\nu_k e^{z_0}=\nu_k e^h$, writing a
law applied to a function for its integral. Use the counting
exponential of Section~\ref{sec:cost} for the actual jumps with
field $z_u(T_{j\alpha}\eta)-z_u(\eta)$. The sum of these jumps
equals $h(X(T))-z_0(X(0))-\int_0^T\partial_u z_u(X(u))\dd u$.
The compensator integrates $e^{-z_u}G_{\rm mic}e^{z_u}$.
Since $\partial_u z_u=-e^{-z_u}Q e^{z_u}$, the log likelihood is
\[
 h(X(T))-z_0(X(0))
    +\int_0^T(e^{-z_u}S e^{z_u})(X(u))\dd u.
\]
Its exponential has expectation one from each initial state. The
entropy inequality with the tilted initial law therefore gives
\[
 \mu_T h-\mu_0 z_0\le
 K-\int_0^T\mu_u(e^{-z_u}S e^{z_u})\dd u .
\]

For each unordered reversible pair in $S$, with masses $v,w$
and exponent difference $l$, the negative integrand contributes
\[
 v+w-ve^l-we^{-l}\le(\sqrt v-\sqrt w)^2 .
\]
Let $E_1$ be the square-root energy for directed nearest $10\to01$
counted once. The single exchanges in $S$ cost $E_1$.
Route $110\to011$ by $110\to101\to011$. Squaring costs a factor
two. Each nearest edge can occur at most once as the first leg
and once as the second, since the edge location and the full word
determine the triple in each role. Thus all pairs cost at most
$5E_1$. Apply \eqref{eq:budget} with multiplier one to the
actual generator. The costs satisfy $K_+\le K$ and
$K_-=K_++H_0-H_T$. Splitting each nearest root difference through
$\sqrt f$ with coefficients $1+1/\delta,1+\delta$ on forward and
reverse squares gives
\[
 \int_0^T E_1\dd u
 \le(2+\delta+1/\delta)K+(1+\delta)(H_0-H_T).
\]
Both costs use the same flow, and no reverse jump of the actual
generator is required. With $\delta=1/5$ the coefficient of
$H_0-H_T$ after the pair estimate is $5(1+\delta)=6$, and the
total dynamic cost coefficient is $1+5(2+\delta+1/\delta)=37$.
Subtracting the equal log normalizers gives
\[
 \mu_T h-\log\nu_k e^h+6H_T
 \le \mu_0 z_0-\log\nu_k e^{z_0}+6H_0+37K .
\]

Choose $h$ to be the log density of the product with parameters
$\max(r_i^1,k)$ relative to $\nu_k$. It is increasing, its
exponential has integral one and its value is the sum of the
tangents $h_k(r_i^1)+h_k'(r_i^1)(X_i-r_i^1)$. At the initial
end the product $\Pi^-$ with parameters $\min(r_i^0,k)$ is
dominated by $\nu_k$ using common uniforms. Hence
\[
 \mu_0 z_0-\log\nu_k e^{z_0}
 \le D(\mu_0\Vert\Pi^-)
 =K_0+\mu_0\log(\mathrm d\Pi^0/\mathrm d\Pi^-).
\]
The log ratio is precisely the sum of the initial tangents of
$h_k$. Similarly the log density of a product of parameters $r_i$
relative to fair bits is the sum of the tangents of $e+\log2$.
At $r^1$ the terminal expectation of this sum is at most $H_T$
by nonnegativity of the remaining divergence. At time zero with
$r^0$ the remaining divergence is
$K_0$. This gives \eqref{eq:end} since $7K_0+37K\le37K_{\rm all}$.
\end{proof}

\subsection{Closing the step by a distant return}

\begin{proposition}\label{pr:momentcut}
For each finite microscopic $T$, integer $j$ and $0<a<k<b<1$,
the independent step on the line satisfies
\begin{equation}\label{eq:mgf}
 \E_{a,b}\exp\left(
  \frac{[A]Y_T(j)-j[C_\Psi]+T[q_\Psi-JA]}{37}
 \right)\le1 .
\end{equation}
\end{proposition}
\begin{proof}
Keep $T,j$ fixed while taking rings of size $n\to\infty$.
On an arc containing $[-n/4,n/4]$ use the step at zero.
On the remaining arc return monotonically and linearly from $b$
to $a$, with successive differences $O(1/n)$, rounding arc ends
to sites. This defines $r^0$. For $r^1$ move just the sharp step
to $j$. The random variable inside the expectation on the left of
\eqref{eq:end} is exactly
\[
 [A]Y_T^{(n)}(j)-j[C_\Psi]+R_n,\qquad
 R_n=\sum_{i\ {\rm on\ return}}\omega_i\cJ_i(T),\quad
 \omega_i=A(r^0_{i+1})-A(r_i^0).
\]
Indeed $X_i(T)-X_i(0)=\cJ_{i-1}(T)-\cJ_i(T)$. Summing with
\emph{terminal} coefficients gives
\[
 \sum_i \big(A(r_{i+1}^1)-A(r_i^1)\big)\cJ_i(T)
 =[A]\cJ_j(T)+R_n.
\]
For $j>0$ the step shift replaces $b$ by $a$ on $1,\ldots,j$
in the remaining initial-row terms, giving
$-[A]\sum_{i=1}^j X_i(0)-j[C_\Psi]$. For $j<0$ it replaces
$a$ by $b$ on $j+1,\ldots,0$, giving the same oriented expression.

For a bounded random variable $Z$, the inequality
$\E_W Z\le D(W\Vert P)$ for all tilts implies $\E_P e^Z\le1$
by taking the tilt proportional to $e^Z$. Apply this to the
endpoint variable divided by 37, bounded at fixed $n$ in its
original row form. We can now take the limit under the original
product-start law.

The central cut converges in distribution to the line variable
by Section~\ref{sec:graph}. We claim
$R_n\to T\int_b^a J\dd A$ in probability.
The weights have bounded sum of absolute values and maximum
$O(1/n)$, since $A$ is Lipschitz on $[a,b]$. Truncate each return
current to an open interval of radius $D$ about its cut. Uniformly
for $n$ large enough, the $L^1$ error tends to zero as $D\to\infty$
at fixed $T$, by the ordered-chain estimate and Cauchy--Schwarz
with the second moment of the cut proposal count. Thus the entire
weighted truncation error tends to zero in $L^1$ in this order
of limits. For fixed $D,T$ the truncated variables have bounded
second moments and are independent at separation larger than
$2D+2K$ in cyclic distance. Each weight therefore couples in
the variance sum to at most $4D+4K+1$ other terms including
itself. The variance is bounded by
$C_{D,T}\max_i|\omega_i|\sum_i|\omega_i|=O_{D,T}(1/n)$.

In each truncated neighborhood the initial parameters differ
from the central value by $O_D(1/n)$, uniformly also at the two
ends of the return. Couple the bits with homogeneous ones by
common uniforms and use the same clocks. For fixed $D,T$ the
mean error tends to zero, by the mismatch probability and the
proposal bound. In the homogeneous law removing the truncation
gives mean $T J(r_i^0)$ by stationarity, uniformly in the parameter.
This follows also by comparison with a larger homogeneous ring
and the same chain estimate. Consequently the truncated variance
bound, first letting $n\to\infty$ and then $D\to\infty$, gives
the claim by Riemann summation. Integration by parts yields
\[
 \int_b^a J\dd A=[q_\Psi-JA] .
\]
The kink of $A'$ causes no atom since $A$ is absolutely continuous
on this interval. Joint convergence holds because the second
limit is deterministic. Passing first with the exponential
truncated above and then using monotone convergence proves
\eqref{eq:mgf}. The argument applies separately at every $T$.
\end{proof}

\subsection{Discrimination of the two proposed jumps}

\begin{proof}[Proof of Theorem~\ref{th:cut}]
On the candidate ray with $Y/T=c$ the statistic in
\eqref{eq:mgf} before division by 37, per unit time and ignoring
rounding, is
\[
 [A]c-s[C_\Psi]+[q_\Psi-JA]=[q_\Psi]-s[\Psi].
\]
Indeed $J(r)-sr=c$ at both endpoints. Integrating $A(J'-s)$
by parts against the vanishing endpoint residual $J(r)-c-sr$
gives $6P(a)+P(k)$, where
\begin{equation}\label{eq:P}
 \begin{aligned}
 P(v)&=\int_v^b(c+su-J(u))e''(u)\dd u\\
 &=c\log(b/v)+(c+s)\log((1-v)/(1-b))
   -(b+b^3-v-v^3).
 \end{aligned}
\end{equation}
Here $J e''=1+3u^2$. In particular $P(a)=[q]-s[e]$.
For the absolute-value entropy $|r-k|$ the same integration with
second derivative $2\delta_k$ gives $2(c+sk-J(k))$.

For $a=1/10$, $b=1/4$, $k=19/100$ one obtains
$s=6931/8000$, $c=97/16000$ and $c+sk-J(k)=5319/50000000>0$.
Direct substitution gives the rational enclosures
\[
 \begin{aligned}
 -5.824233\cdot10^{-6}&<P(a)<-5.824232\cdot10^{-6},\\
 4.147170\cdot10^{-5}&<P(k)<4.147171\cdot10^{-5},\\
 0<[A]&=6\log\frac{b(1-a)}{a(1-b)}
           +\log\frac{b(1-k)}{k(1-b)}<6.944 .
 \end{aligned}
\]
For reproducibility, for every log argument $x\ge1$ substitute
$z=(x-1)/(x+1)$ and use the two bounds
\[
 2\sum_{i=0}^{23}\frac{z^{2i+1}}{2i+1}
 \ \le\log x\le\
 2\sum_{i=0}^{23}\frac{z^{2i+1}}{2i+1}
     +\frac{2z^{49}}{49(1-z^2)} .
\]
They follow by integrating the geometric series for $2/(1-z^2)$.
Thus $6P(a)+P(k)>6.5263\cdot10^{-6}$.
On the event in the theorem, the numerator in \eqref{eq:mgf} is
at least $3\cdot10^{-6}T-|[C_\Psi]|$ by the derivative jump
bound and rounding of $j$. Markov's inequality proves the result.
\end{proof}

For $a=1/12$, $b=1/4$, the speed and intercept are $125/144$
and $13/2304$. The absolute-value production at $5/24$ is
$1/6144>0$, while the same rational bounds give
$P(a)<-1.88\cdot10^{-4}$. To see the limitation even with a
varying threshold, factor
\[
 c+su-J(u)=(u-a)(u-b)(3u^2-2u+13/48).
\]
On $[a,b]$ the residual changes from negative to positive at
$k_*=(4-\sqrt3)/12$, so $P$ is largest there. The distance to
$19/100$ is less than $0.0011$. On the intervening interval
$0.188<u<0.191$ the factorization gives
$|(c+su-J(u))e''(u)|<0.001$ (the quadratic has magnitude
less than $0.003$, $|u-a|<0.108$, $|u-b|<0.062$, $e''<7$).
Equation~\eqref{eq:P} gives $P(19/100)<2.318\cdot10^{-5}$
by the same series. Thus $6P(a)+P(k)$ stays negative for every
such threshold. This calculation leaves the second microscopic
experiment open.

\section{Exclusion on a spacetime box from arbitrary starts}\label{sec:restart}

We return to Euler units. Fix a translate in space and time of
\[
 U_*(t,x)=\min\{-ax+tJ(a),-bx+tJ(b)\}.
\]
Write $x_*(t)$ for its interface. Fix a bounded open spacetime
rectangle $\mathcal O$ in positive time on the line, or in a
spatially injective ring chart, containing an interior point of
the interface. Heights use the current convention of
Section~\ref{sec:main}.

\begin{theorem}\label{th:exclude}
For $a=1/10$ and $b=1/4$ there exist $\xi_*,c_*>0$ depending on
the fixed rectangle and front such that for all sufficiently large $N$,
\[
 \sup_\eta\PP_\eta\left\{
   \inf_{z\in\R}\sup_{(t,x)\in\mathcal O}|H(t,x)-U_*(t,x)-z|
             \le\xi_*\right\}\le e^{-c_*N}.
\]
\end{theorem}

An arbitrary starting row may have order $N$ divergence from a
step product even with small primitive error. We first obtain the
joint row estimate needed to use Theorem~\ref{th:cut} at a later time.

\subsection{Conditional identification on both sides}

Let $p(t,x)$ be $a$ to the left and $b$ to the right of the
interface, with either value on it. Let $\Pi_{t,I}$ be the product
on sites $i/N$ in an interval $I$ with parameters $p(t,i/N)$.

\begin{lemma}\label{le:phase}
For $a=1/10$ or $1/12$, $b=1/4$, suppose along a sequence of
inputs an event $F_N$ of probability $\exp(-o(N))$ forces the
uniform error up to an additive constant for the corresponding
$U_*$ to be at most $\delta_N\to0$.
For every closed rectangle $D\times I$ compactly inside
$\mathcal O$,
\begin{equation}\label{eq:patch}
 \int_D\frac1N D\big(\cL(X(Nt)\big|_I\mid F_N)\Vert\Pi_{t,I}\big)
 \dd t\longrightarrow0 .
\end{equation}
\end{lemma}
\begin{proof}
Enlarge the spatial interval slightly within the box. Divide time
into finitely many short slabs, allowing small time margins, so a
single buffered open line controls this whole enlarged interval
on each slab. For a ring choose the duration small enough for the
buffer to fit. At the deterministic bottom of each slab start
the line from the unconditioned row restriction and couple the
future proposals. By Section~\ref{sec:graph} failure has probability
$O(e^{-cN})$ before conditioning. On success the lifts differ
by a single constant on the observed rectangle. The line uses
zero minus the scaled prefix count, hence a deterministic origin
even with its random starting row.

Condition on $F_N$ and successful coupling. The projected line law
$W$ has entropy $o(N)$ against its original law $P$. At one fixed
point bin the difference of line height and $U_*$ to mesh $1/N$.
There are $O(N)$ bins because both functions are bounded on the
line chart. For bin probabilities $p_l$ and projected conditional
laws $W_l$,
\[
 \sum_l p_l D(W_l\Vert P)
 =D(W\Vert P)+I(\text{line path}\,;\,\text{bin})
 \le o(N)+\log O(N).
\]
Here $I$ in the middle term denotes mutual information, bounded
by the bin entropy. Discard bins with cost above $N\epsilon_N$
where $\epsilon_N\downarrow0$ and the average divided by
$N\epsilon_N$ tends to zero. Their conditional probability
vanishes. Align $U_*$ by adding the left endpoint of the chosen
bin. On coupling success the line error relative to $U_*$ before
alignment has oscillation at most $2\delta_N$ over the observed
slab. The aligned uniform error is at most $2\delta_N+1/N$.
Thus every retained bin has its own deterministic test plane.
Its dynamic budget divided by $N$ is at
most $\epsilon_N$. We work under one such law, with bounds uniform
in the retained bins.

On an affine phase let $U$ be the aligned plane and denote the
constant density by $p$. For each nonnegative smooth $\chi$
compactly supported there in the slab interior, the three
integrated averages against $\chi$ of
\begin{equation}\label{eq:three}
 r-p,\qquad J(r)-J(p),\qquad B_p(r)
\end{equation}
tend to zero. Indeed use the two scalar identities of
\eqref{eq:micro} on $w(t,x,h)=\chi(t,x)(h-U(t,x))$, with $M=N$.
Terms differentiating $\chi$ vanish in the limit since $h-U=o(1)$
on its support, also after the fixed sampling shift. The other
derivatives give $p-r$ and $J(r)-J(p)$.

For the third expression take, for fixed $v>0$, the two nonnegative
tests $w_\pm=\chi(v\pm(h-U))_+^2$. They have bounded $C^{1,1}$
norms for fixed $v$ and zero endpoint weights. Differentiate before
using uniform agreement. The entropy inequality yields
\[
 \begin{aligned}
 0\le{}& v^2\int\av{e(r)\chi_t+q(r)\chi_x}\dd t\\
 &{}\pm2v\int\av{\chi\{e(r)(J(r)-J(p))+q(r)(p-r)\}}\dd t+o(1).
 \end{aligned}
\]
The first integral is bounded independently of $v$. Divide by
$2v$, take $N\to\infty$ first and then $v\downarrow0$.
The two inequalities bound the limsup of the absolute second
integral by $C_\chi v$, uniformly over the retained bins. The
integrand in braces is
\[
 -B_p(r)+e(p)(J(r)-J(p))-q(p)(r-p).
\]
The first two limits now give the third in \eqref{eq:three}.
This calculation uses no signed entropy test.

For the left state the maximum $1/8-6(a-1/4)^2$ from
\eqref{eq:D} is negative for both choices. Thus the first two
limits force the weighted mean squared error to vanish. At
$b=1/4$, writing $x=r-b$, we have
$D_b=x^2/8-3x^4$. The equal mixture of $b\pm1/\sqrt{24}$
has mean $b$ and mean current $J(b)$. Both values are admissible.
The first two moments alone leave this mixture undetected.

We show that for some constant $\kappa>0$,
\begin{equation}\label{eq:sep}
 D_b(r)/10-B_b(r)\ge\kappa(r-b)^2\qquad(0\le r\le1).
\end{equation}
Put $z=x^2$ and $W=\int_0^1 y(1-y)e''(b+xy)\dd y$. The chord
formula in Section~\ref{sec:ranges} gives
\[
 B_b(r)=x^4\int_0^1 y(1-y)e''(b+xy)
       \{1/8-3z(1+y+y^2)\}\dd y .
\]
Since $e''\ge4$, $W\ge2/3$ and for $z>0$
\[
 \frac{D_b/10-B_b}{z}
 \ge(1/8-3z)(1/10-zW)+\frac85 z^2 ,
\]
using $12\int_0^1 y(1-y)(y+y^2)\dd y=8/5$.
For $z\le1/24$, $b+xy\ge b(1-y)$ and
$b+xy\le b+1/\sqrt{24}<1/2$. Hence
$e''(b+xy)\le4/(1-y)+2$ and $W\le7/3$.
Then $1/10-zW\ge1/10-7/72>0$, and the last term is strictly
positive at $z=1/24$. For $z>1/24$ insert $W\ge2/3$ in the
favorable direction. The lower bound becomes
\[
 1/80-(23/60)z+(18/5)z^2,
\]
with discriminant $-119/3600$. These bounds have a positive
uniform minimum, including the limit at zero, proving
\eqref{eq:sep}. Since $D_b(r)=J(r)-J(b)-J'(b)(r-b)$, the
first two limits of \eqref{eq:three} annihilate its integral
against $\chi$. The third does the same for $B_b$. Thus
\eqref{eq:sep} forces vanishing weighted squared error on this
side too.

Finally keep whole blocks inside a phase away from a thin interface
tube and the rectangle and slab edges. Bound the Shannon entropy
of the restricted row below by the sum of the conditional block
entropies given the full exterior and count, as in
Section~\ref{sec:exact}. Including the cross entropy to the product,
the divergence on the entire row in $I$ is at most
\[
 \sum_{D'\ {\rm kept}}
 \left\{a_{D'}(t)+\log(|D'|+1)
     +|D'|\E D(\Ber(r)\Vert\Ber(p))\right\}
 +C\,\#\{\text{omitted sites}\}.
\]
Indeed the omitted sites have bounded per-site cross entropy since
$a,b$ are interior. On each retained block the cross entropy at
count $|D'|r$ is exactly
$|D'|\{D(\Ber(r)\Vert\Ber(p))-e(r)\}$. Its second term cancels
the leading log slice size in the Shannon lower bound. Also
$D(\Ber(r)\Vert\Ber(p))\le(r-p)^2/(p(1-p))$ by $\log x\le x-1$.
Use \eqref{eq:block} and cutoffs equal to one on the kept compact
phase subsets. Integrate and divide by $N$, then shrink the tube
and edge widths after taking the limit. Partial blocks cost a
vanishing fraction. This is a bound on the joint row, which could
not be deduced by adding upper bounds on separate spatial marginals.

Return from the bins by convexity of divergence. Failed couplings
have negligible conditional probability after division by
$\PP(F_N)$, and any discarded law costs at most $CN$ per row
because the product parameters are interior. Summing over the
finite time subdivision proves \eqref{eq:patch}.
\end{proof}

\subsection{A deterministic restart}

\begin{proof}[Proof of Theorem~\ref{th:exclude}]
If the conclusion failed, take tolerances and putative exponents
$1/j$ and choose arbitrarily large increasing $N_j$ and inputs
with agreement probabilities greater than $e^{-N_j/j}$.
This gives the events $F_N$ of Lemma~\ref{le:phase} along a
subsequence.

Choose a closed interval of restart times $D$ of positive length
near an interior point of the interface, and a fixed short Euler
duration $\tau>0$. Choose them small enough to fit a common
spatial interval $I$ inside the observed rectangle, containing
each restart front and the front $\tau$ later with a buffer of
width $D_0\tau$ on both sides. The constant $D_0$ is chosen
first and sufficiently large for Section~\ref{sec:graph}. The
later front times are also interior. Choose a deterministic
$u_N\in D$ at which the conditional row divergence on $I$ is at
most twice its average over $D$. By \eqref{eq:patch} this is
$o(N)$, since $|D|$ is fixed and positive. This choice uses the
conditional law and is independent of the realized path.
Round $Nx_*(u_N)$ to a cut
$i_N$. Taking the step product $\Pi$ with its step there changes
the divergence by at most $O(1)$, since only boundedly many
interior parameters change.

Let $X$ be the buffer row at $Nu_N$ and let $Y'$ consist of the
internal proposals for the next $\tau N$ units of microscopic
time. Under the original law their joint law is $P_X\otimes R$,
where $R$ is the fresh proposal law. Denote the joint law under
$F_N$ by $W$. Data processing gives
$D(W\Vert P_X\otimes R)\le-\log\PP(F_N)=o(N)$. For any row
reference $\Lambda$ dominating $W_X$, the chain rule reads
\[
 D(W\Vert\Lambda\otimes R)
 =D(W_X\Vert\Lambda)+\E_{W_X}D(W_{Y'\mid X}\Vert R).
\]
The second term is the same for both choices of row reference.
Consequently
\begin{equation}\label{eq:joint}
 \begin{aligned}
 D(W\Vert\Pi\otimes R)
 &=D(W_X\Vert\Pi)+D(W\Vert P_X\otimes R)-D(W_X\Vert P_X)\\
 &=o(N).
 \end{aligned}
\end{equation}
There is no assumption of fresh proposals under conditioning.

Run the open buffer on these variables and measure the change
from the initial cut $i_N$ to the final cut
$i_N+\lfloor s\tau N\rfloor$, including the negative initial
count between them. Under the original coupling the buffer and
true values agree except on an event of probability
$Ce^{-c'\tau N}$ by Section~\ref{sec:graph}. This error remains
negligible under $F_N$. Along the interface each plane increases
at rate $J(a)-as=J(b)-bs=c$. The unknown additive constant
cancels, and the two cut roundings cost $O(1/N)$ in Euler height.
Hence the buffer value divided by $N$ differs from $c\tau$ by
at most $2\delta_N+O(1/N)$ on successful agreement. Since $\tau$
is fixed, with $W$-probability
tending to one the open-buffer value in particle units exceeds
$(c-4\cdot10^{-7})\tau N$.

Under $\Pi\otimes R$ extend independently to the full step and
fresh line clocks. The same chain bound and Theorem~\ref{th:cut}
give probability at most $Ce^{-c''\tau N}$ for that open-buffer
event. For any event with reference probability $q_*$ its
probability under a law of divergence $D_*$ is at most
$(D_*+\log2)/\log(1/q_*)$, by projecting onto its indicator.
This contradicts \eqref{eq:joint}.
\end{proof}

The result concerns a fixed spacetime observation with an interior
interface. The one-cut estimate uses the product preparation.
Neither conclusion identifies the actual evolution. For the
$1/12$ step Lemma~\ref{le:phase} would permit the same transfer
given an exponential separation at the product cut. A probability
merely tending to zero would not suffice in \eqref{eq:joint}.

\section{Finite capacities and weighted products}\label{sec:capacity}

Let the alphabet be the full set $\{0,\ldots,K_*\}$, $K_*\ge1$,
with a fixed one-site law of positive masses $\pi(j)$. Use a finite list as
before conserving the sum, and assume $\pi^{\otimes n}$ stationary
on all sufficiently large rings. Suppose each feasible adjacent
right transfer of one unit has a uniformly positive rate component
in every context. More generally we can use the weighted energy
comparison specified below. Define
\[
 Z(\theta)=\sum_j\pi(j)e^{\theta j},\qquad
 \pi_r(j)=\pi(j)e^{\theta j}/Z(\theta),\qquad
 e(r)=r\theta-\log Z(\theta)
\]
with $\theta$ chosen for mean $r$. Pure endpoints are limiting
laws. Use these products in \eqref{eq:current}, with actual
integer changes of letters, height slope minus occupation, and
density range $[0,K_*]$.

\begin{theorem}\label{th:finite}
For concave or convex current under these assumptions, there is
a finite $P>8$ for which \eqref{eq:main} holds under
$N\gamma^P\ge C_0$ and $0<\gamma\le\gamma_0$, using the actual
initial lift. For nonaffine current there are $b,\nu>0$ for
which the specific relative entropy in \eqref{eq:kl} is at most
$C N^{-\nu}$ under the same time and event conditions, with cells
of lengths comparable to $N^{-b/4}$, product factors
$\pi_{\widehat p_i}$ and clipping to $[N^{-1},K_*-N^{-1}]$.
The spatial window and concentration
conclusions hold with the corresponding products and possibly a
smaller positive power.
\end{theorem}

We give an elementary polynomial block bound to make the required
static input explicit. For stronger canonical logarithmic Sobolev
estimates see Yau \cite[(2.1)--(2.5) and Theorem A]{Yau}.
No log-concavity of the one-site weights will be needed.

\subsection{A polynomial estimate on a weighted slice}

Let $\pi_{B,m}$ denote $\pi^{\otimes B}$ conditioned on total $m$,
and $\mathcal D_{B,m}(v)$ the sum, under this law, of squared
differences of $v$ over feasible right unit transfers between
adjacent sites of the block.
Reverse orientations cost at most a fixed factor by changing
variables, since only two letters change.

\begin{lemma}\label{le:weighted}
There are constants $C,L_0<\infty$ depending only on $K_*,\pi$
such that for all feasible totals and $v\ge0$,
\[
 \Ent_{\pi_{B,m}}(v^2)\le C B^{L_0}\mathcal D_{B,m}(v),\qquad
 -\log\pi_{m/B}^{\otimes B}\{\textstyle\sum_i\eta_i=m\}
       \le C\log(2B).
\]
\end{lemma}
\begin{proof}
We first bound the variance by a polynomial times the energy.
A type $n=(n_0,\ldots,n_{K_*})$ records the multiplicities of
letters. Its probability on the slice is
\[
 w(n)=\frac{B!}{\pi^{\otimes B}\{\sum_i\eta_i=m\}}
        \prod_{j=0}^{K_*}\frac{\pi(j)^{n_j}}{n_j!},
 \qquad \sum_j n_j=B,\quad \sum_j jn_j=m.
\]
There are at most $(B+1)^{K_*+1}$ feasible types. Given a type,
the word is uniform on its permutations. Decompose variance into
conditional variance and the variance of the type means.

Within a type, apply an independent uniform permutation to a
uniform word. The resulting word is conditionally uniform for
each starting word. Implement each permutation by a fixed list
of at most $B$ transpositions. Conditional on the permutation,
at every step the word is uniform on the type. Cauchy--Schwarz
and the two-copy formula for variance therefore bound this part
by $B^2$ times the sum of all transposition energies, averaged
over types.

For the means, connect two types $n,n'$ by sampling their segment
at $j/B$, $0\le j\le B$, and rounding each point. Floor its
coordinates, then fill the missing positions. Their number is a
bounded integer $l$ and the missing mass is an integer between
zero and $K_*l$, by the fractional parts. It is realizable since
the alphabet is consecutive. Each rounded type differs from the
segment by a bounded amount in every coordinate, and consecutive
rounded types differ by a bounded amount. Linearly interpolate
$\log(k!)$ between integers. This is convex with slopes bounded
by $\log(B+1)$. Before rounding the interpolated log type weight
is concave, so each visited type $\widetilde n$ satisfies
\[
 w(\widetilde n)\ge c B^{-C}\min(w(n),w(n')) .
\]
To couple neighboring uniform type laws choose uniformly the
required surplus letters by symbol and assign the deficit
symbols uniformly to those positions. Permutation invariance
gives the target law. Jensen bounds the squared difference of
type means by the expected squared change under this coupling.

To check the weights in this estimate, write $\bar v(n)$ for a
type mean and $n^0=n,\ldots,n^B=n'$ for one rounded path. Denote
the coupling of types $n^j,n^{j+1}$ by $\Gamma_j$. Then
\[
 w(n)w(n')(\bar v(n)-\bar v(n'))^2
 \le B\sum_{j=0}^{B-1}\frac{w(n)w(n')}{w(n^j)}
  \, w(n^j)\E_{\Gamma_j}(v(X)-v(Y))^2 .
\]
The ratio is at most $C B^C$ by the path weight bound. Multiplying
the first marginal of $\Gamma_j$ by $w(n^j)$ gives the slice
law restricted to type $n^j$. For each source word $X$, bound the
conditional expectation by the sum over all possible targets $Y$.
They differ from $X$ on at most $L_1$ sites for a fixed $L_1$.
The two-copy variance formula sums the display over only polynomially
many endpoint pairs and steps. We have therefore reduced both
variance terms to a polynomial times the sum of slice energies of
sum-preserving changes on lists of at most $L_1$ sites, taking
$L_1\ge2$ to include transpositions.

Here is the comparison of this last sum to $\mathcal D_{B,m}$.
For each ordered list gather its letters at the left end by a
prescribed sequence of adjacent swaps. For example, move the
$i$th listed letter into position $i$ after placing the previous
ones, using at most $L_1 B$ swaps in total. Redistribute the fixed
total there and undo the gathering permutation. Redistribution
can pack units to the left and then reverse the packing for the
target list. As long as there is a vacancy of capacity to the
left of a positive letter, some adjacent left transfer is possible.
Each such step decreases the first moment until packing is complete.
A swap of values $a,b$ takes $|a-b|\le K_*$ adjacent unit moves
in one direction from the initially larger site to the other,
stopping at $(b,a)$. Here both
orientations are available in the square differences by the
fixed weight ratio. Intermediate words thus differ from permutations of
the starting word in only boundedly many letters. Their slice
probability ratios to the start are bounded by a fixed constant.

For a charged unit edge, record the list, its original and final
letters, the phase of the route, the index of the prescribed swap
or redistribution step and, within a swap, the two letters before
that swap and the unit step number. The swap index counts even
swaps of equal letters. There are only polynomially many records.
From the intermediate word restore the unfinished
pair, if any, and invert the completed permutations on the letters
outside the list. During redistribution the list is at the front
and its original letters are recorded. During the return its
changed letters occupy known positions of the permutation.
Thus the record and oriented edge recover the source word and
update. Cauchy--Schwarz along the polynomial-length routes,
the weight bound and this multiplicity prove the polynomial
variance estimate.

The smallest positive slice atom is at least $(\min_j\pi(j))^B$.
Normalize $\E v^2=1$ on the slice. Then $0\le v\le
(\min_j\pi(j))^{-B/2}$, so the elementary estimate in
Lemma~\ref{le:slice} bounds the entropy by $CB\E(v-1)^2\le
2CB\Var v$. This proves the first assertion after increasing
the power.

For the second, the mean as a function of activity $z=e^\theta$
is rational with expansion $(\pi(1)/\pi(0))z+O(z^2)$ at zero.
The deficit from $K_*$ has the analogous expansion in $1/z$.
In the interior the derivative in $\theta$ is the positive
variance. Thus for $0<m<K_*B$ both $z$ and $z^{-1}$ are at
most $CB$, and every $p_j=\pi_{m/B}(j)$ is at least $cB^{-C}$.
Round the expected type $Bp$ by the same procedure, retaining
the exact mass. Each $n_j-Bp_j$ is bounded. In
$\sum_j n_j\log(n_j/(Bp_j))$ keep only positive terms.
For $Bp_j\ge1$ these are bounded by a constant using
$\log(1+x)\le x$, and for $Bp_j<1$ they are $O(\log(2B))$
by the probability floor. The multinomial log probability of
this type differs from the negative of that sum by at most
$C\log(2B)$, by integrating $\log x$ to bound log factorials.
The two pure totals cost zero.
\end{proof}

\subsection{Changes to the microscopic and macroscopic proofs}

\begin{proof}[Proof of Theorem~\ref{th:finite}]
Write $\pi^\otimes$ for the appropriate product of the original
weights and
$\tau_\alpha=\pi^\otimes(u_\alpha)/\pi^\otimes(v_\alpha)$.
The weighted column is
\[
 d=\sum_\alpha c_\alpha
       (\tau_\alpha\one_{v_\alpha}-\one_{u_\alpha}).
\]
Its cyclic sum vanishes by the assumed stationarity, after division
by the positive mass of each word. Repetition extends this to short
cycles. The overlap argument gives a potential $g$. At every mean
$r$, conservation gives
$\tau_\alpha\pi_r^\otimes(v_\alpha)=\pi_r^\otimes(u_\alpha)$.
Thus all tilted products are stationary on rings. Pairing the
column with the spatial first moment gives as before
\[
 G(r)=\E_{\pi_r^\otimes}g,\qquad
 J(r)=\Var_{\pi_r}(\eta)G'(r),\qquad q=\theta J-G .
\]
Indeed the covariance with the count is the derivative in
$\theta$, and $\mathrm dr/\mathrm d\theta=\Var_{\pi_r}(\eta)$.
Consequently $e'=\theta$, $e''=1/\Var_{\pi_r}(\eta)\ge1/K_*^2$
and $q'=e'J'$. The expansions in Lemma~\ref{le:weighted} show
$|\theta|\le C(1+|\log\min(r,K_*-r)|)$ and $J$ vanishes at
the endpoints. The flux and mean are rational in activity, and
the mean has nonzero first derivative in the endpoint coordinates
$z$ and $1/z$, respectively. The analytic inverse function theorem
there and at interior points makes $J$ analytic in a neighborhood
of the closed density interval.

For the path calculation take $a^-=c_\alpha\tau_\alpha u_s(T\eta)$
and $S(u)=D(u\Vert\pi^\otimes)$. Then the log ratio in
\eqref{eq:budget} is precisely the change in the log density
relative to $\pi^\otimes$. The linear term is the expected weighted
column. The entropy range is $O(M)$ on the line and the same
regularization works with $\pi^\otimes$ as the initial reference.
For $v=\sqrt{u/\pi^\otimes}$ the rule energy is now
\[
 \sum_{j,\alpha}\sum_{\eta:\,\eta_{j:j+K-1}=u_\alpha}
 c_\alpha\pi^\otimes(\eta)(v(T_{j\alpha}\eta)-v(\eta))^2
 =\sum(\sqrt{a^-}-\sqrt{a^+})^2 .
\]
The required weighted version of \eqref{eq:energy} controls the
sum of the analogous right unit-transfer terms at rate one by
a constant times this energy plus one, uniformly on lines.
It follows directly from the assumed rate floor apart from a
bounded end strip. Each missing term there is bounded by a constant
using the fixed ratios of the weights. Cutting a ring gives the
same comparison.

Conditioning on exterior and sum preserves the unit edges. The
conditional product on the slice is independent of activity.
In Lemma~\ref{le:weighted} use the square root of the density of
the conditional law relative to the slice. On each fibre this
is $v$ times a constant, the square root of the ratio of reference
to actual fibre probabilities. Thus weighting by the actual fibre
probabilities recombines the weighted energies above. The integrated
specific cost in \eqref{eq:block} is now bounded by
\[
 C\big(B^{L_0}/M+\log(2B)/B\big).
\]
The count has at most $K_*B+1$ values. Choose $B\asymp M^\kappa$
with $0<\kappa<1/(L_0+1)$. The previous disjoint-window,
conditional information and log comparisons give a replacement
error $O(M^{-\beta})$ for some $\beta>0$. In detail, the realized
relative log is
$\ell_i=\log(P_i(\eta_i)/\pi(\eta_i))$. Its negative tail is
bounded by $(K_*+1)e^{-z}$ at level $z$ and its positive part is
bounded by $|\log\min_j\pi(j)|$. The factors $\tau_\alpha$ in the
target change of measure are uniformly bounded. The comparison
product log is $\theta(r)\eta_i-\log Z(\theta(r))$ and has size
$O(\log(2B))$ on realized letters, by the probability floor of
Lemma~\ref{le:weighted}. Pure blocks use the realized limiting
log. Hence the errors are bounded by a constant times the square
root of the last cost bound times $\log(2M)$, plus
$C(B^{-1}+B/M+M^{-1/2})\log(2M)$, which gives the stated power.

For the prefix calculation use
$Q_i=\log(u_s(\eta_{\le i})/\pi^\otimes(\eta_{\le i}))$.
At the complete prefix its increment is the log ratio of
projected $a^-,a^+$, including $\tau_\alpha$. Beyond that prefix
the letter reference cancels, giving the same conditional laws
and precisely \eqref{eq:one}. At shorter prefixes the matched
product weights on the two sides agree. The constants $-\log Z$
cancel and the relative logs differ in sum by
$\theta(r)s_{\alpha a}$. Weight motion still uses the target
log at a disjoint site, of product expectation $e(r)$. These
facts give \eqref{eq:micro} with the new $e,q,J$ and error power.
Finally
\[
 \E\big[\ell_i-\theta(p)\eta_i+p\theta(p)-e(p)
                  \mid\eta_{<i}\big]=D(P_i\Vert\pi_p).
\]
All signs in the contact proof follow from concavity, the
covariance formula and the lower bound on $e''$. Spatial slopes
and jump sizes are now bounded by constants depending on the
alphabet and list. Taking $P>8$ with $(P-2)\beta>5$ gives
$M=c_1N\gamma^2\ge c_1C_0\gamma^{2-P}$, so the error in
\eqref{eq:contr} still gives a contradiction. This proves the
height assertion.

For the entropy assertion take
$0<b<\min(1/P,1/16,\beta)$, $\epsilon=N^{-b}$,
$h=\epsilon^{1/2}$ and $\ell=\epsilon^{1/4}$. Then
$N\epsilon^8\gg\sqrt N$. For nonaffine concave $J$ the zeros of
$-J''$ are finite and of finite order. Factor them out on the
compact interval. The proof of \eqref{eq:curv} works with $d$
one plus the sum of their orders. Thus \eqref{eq:mod} and the
current comparison give the first two bounds of \eqref{eq:moment}
with $\cR_N$ replaced by $N^{-\beta}$ and $B\asymp N^\kappa$.
Specifically $N^{-\beta}/h=N^{-\beta+b/2}$,
$B/(N\ell)\asymp N^{\kappa-1+b/4}$ and
\[
 \frac{D_0}{h}\le
 C\big(N^{\kappa L_0-1+b/2}+N^{-\kappa+b/2}\log(2N)\big).
\]
Choose $b$ also smaller than
$\min(\kappa,1-\kappa,1-\kappa L_0)$. All three errors then decay
by powers and the tangent moment is $O(\epsilon^{1/(4d)})$.

For clarity, the entropy transfer now uses the chain rule relative
to $\pi^\otimes$. On a block of size $B'$ and mass $m$ the
conditional divergence given exterior and count to $\pi^\otimes$
is the slice deficit plus
\[
 -\log\pi^{\otimes B'}\{\textstyle\sum\eta_i=m\}
 =B'e(m/B')-\log\pi_{m/B'}^{\otimes B'}\{\textstyle\sum\eta_i=m\}.
\]
Adding conditioning to each block in the product chain rule
bounds the full divergence above by the sum of these expectations.
The last term is $O(\log(2B'))$ by Lemma~\ref{le:weighted}. The ring budget transfers the
earlier bound to time $t$, and the log estimate on $\theta$
again makes $e$ globally $1/2$-Hölder. Subtracting the terminal
log density of the clipped product relative to $\pi^\otimes$
uses only counts, with coefficients $O(\log N)$. Its deterministic
remainder per site is
$e(p)-e(\widehat p)-\theta(\widehat p)(p-\widehat p)$,
bounded by $O(N^{-1/2}+N^{-1}\log N)$ by the same modulus.
All errors therefore decay by positive powers. For the window
prediction use the same coloring and note that $\pi_r$ is
Lipschitz in $r$ by the analytic endpoint coordinates.
This completes the proof.
\end{proof}

\section{Scope of the comparison}

The signs in \eqref{eq:signs} allow the entropy calculation to
precede identification of local densities. For the absolute-value
entropy at a contact level $p$, its relative flux
$\sgn(r-p)(J(r)-J(p))$ would make the corresponding determinant
$B_p$ identically zero. A microscopic inequality uniform in that
level with the needed height weights and error control remains
open. The global endpoint estimate \eqref{eq:end} includes an
additional thermodynamic entropy term. It does not give this
local family. Unrestricted nonconcave selection, including the
fate of the proposed $1/12$ to $1/4$ front, remains unresolved.
The results also leave open pointwise equilibrium at shocks and
a simultaneous comparison over starts under common clocks.

\section*{AI disclosure}

This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.3 and generative AI assisted with mathematical derivations, literature analysis, critique, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}